\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[
    unicode,
    colorlinks=true,
    linkcolor=blue,
    citecolor=red,
    urlcolor=purple,
    filecolor=purple
]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\safe}{\mathcal A}
\newcommand{\high}{\mathcal H}
\newcommand{\scl}{\mathcal S}
\newcommand{\B}{\mathcal B}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\word}{\mathcal W}

\newcommand{\Ztwo}{\mathbb Z_2}
\newcommand{\ph}{\delta_t}
\newcommand{\mass}{\mathcal M}
\newcommand{\osc}{\mathcal F}
\newcommand{\Htwo}{H_d^{[-2]}}
\newcommand{\Ptwo}{P_d^{[-2]}}
\hypersetup{pdftitle={First Descent from Shifted Powers under the Collatz Map},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, first descent, shifted powers, positive random walks, natural boundaries, 2-adic critical points}}
\title{\Large\bfseries\MakeUppercase{First Descent from Shifted Powers}\\
  \MakeUppercase{under the Collatz Map}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
An orbit of the shortcut Collatz map lies above its start at time
$t$. How likely is it to have stayed above its start throughout?
For $m$ uniform on the integers in $[2^t,2^{t+1})$, this conditional
probability has order $1/t$ for $m^2-1$ and stays bounded away
from zero and one for $m^d-1$ in every fixed degree $d\ge3$.
A finite injection produces paths that descend and recover
at the lowest possible endpoint. We determine the joint laws
of the parameter valuation and the excess number of odd steps
under both conditionings. The valuation has a discrete limit
for squares and Gaussian fluctuations about a linear center in
higher degrees. The conditional probabilities, scaled by $t$
for squares, have singular continuous limiting empirical laws.
We compute radial limits for the survival and conditional
probability series and prove natural boundaries for both.
For $m^d-2$ the conditional probability decays exponentially
when $d\ge3$. In odd degree the survival probability equals that
of a fair parity word at every positive time.
For polynomial starts with an admissible regular parameter,
we determine the survival rate in terms of local degrees and
odd frequencies at admissible $2$-adic critical values, assuming
these frequencies exist.
Lean~4 proofs cover all numbered mathematical statements.%
\footnote{See \texttt{shifted-powers} in \url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{Introduction}

Suppose that after $t$ steps the orbit of $m^2-1$ lies above
$m^2-1$. How often has it already dipped below its starting
value and recovered? Changing the square to a cube changes the
answer even though the parameter is sampled in exactly the
same way.

We use the shortcut Collatz map
\[
 T(2u)=u,\qquad T(2u+1)=3u+2.
\]
Write $\N=\{0,1,\ldots\}$. For $y\in\N$ let $\sigma(y)$ be the
least $j\ge1$ with $T^j y<y$, or $\infty$ if none exists.
In particular $T(0)=0$ and $\sigma(0)=\infty$.
Choose $m$ uniformly from $\B_t=[2^t,2^{t+1})\cap\N$.
Thus $t=\lfloor\log_2 m\rfloor$ measures the size of the
parameter. For integers $d\ge2$, $t\ge1$ and $y=m^d-1$ put
\[
 P_d(t)=\Prob\{\sigma(y)>t\},\qquad H_d(t)=\Prob\{T^t y>y\}.
\]
These are the survival and endpoint probabilities. There is no
return to $y$ in this window (Corollary~\ref{cor:actual}), so
survival implies the endpoint event. The conditional probability
is therefore $P_d(t)/H_d(t)$. Write $\Ptwo(t),\Htwo(t)$ for
the corresponding probabilities for $y=m^d-2$.

The same argument excludes returns for the second shift. Both
endpoint probabilities are positive at every $t\ge1$.
The horizon is the bit scale of $m$, about $1/d$ of the bit
scale of $y$. We study first descent, leaving open whether an
individual orbit ever reaches one.

Set
\[
 \alpha=\frac{\log 2}{\log 3},\qquad
 q_d=2^{1/d-1},\qquad z_d=\frac{q_d}{1-q_d}.
\]
Unmarked logarithms are natural. Define
\[
 I_2=\alpha\log(2\alpha)+(1-\alpha)\log(2(1-\alpha)),\qquad
 I_d=\frac{\log 2}{d}-(1-\alpha)\log z_d\quad(d\ge3).
\]
We write $f\asymp_d g$ when there are constants $c,C>0$ depending
only on $d$ with $g(t)>0$ and $cg(t)\le f(t)\le Cg(t)$ for all
sufficiently large integers $t$.

\begin{theorem}[Main Theorem I, survival and recovery]\label{thm:rates}
For fixed degree the following estimates hold as $t\to\infty$.
\[
 \begin{array}{lll}
 d=2&
 P_2(t)\asymp t^{-3/2}e^{-I_2t},&
 H_2(t)\asymp t^{-1/2}e^{-I_2t},\\[2pt]
 d\ge3&
 P_d(t)\asymp_d e^{-I_dt},&
 H_d(t)\asymp_d e^{-I_dt}.
 \end{array}
\]
For every $d\ge3$ we have $0<I_d<I_2$, with
\[
 I_2-I_d=\alpha\log\frac{\alpha}{q_d}
     +(1-\alpha)\log\frac{1-\alpha}{1-q_d}.
\]
The endpoint event has positive probability for every $t\ge1$.
For squares $P_2(t)/H_2(t)\asymp 1/t$. For each $d\ge3$
there is $\epsilon_d>0$ such that for all sufficiently large $t$,
\[
 \epsilon_d\le P_d(t)/H_d(t)\le1-\epsilon_d .
\]
\end{theorem}

The table compares the conditional probabilities $P/H$ for the
two starts at the same horizon. Theorem~\ref{thm:minus} proves
the second row.
\[
\begin{array}{lcc}
\toprule
 \text{Starting value}&d=2&d\ge3\text{ fixed}\\
\midrule
 m^d-1 & \asymp t^{-1} & \in[\epsilon_d,1-\epsilon_d]\\
 m^d-2 & \asymp t^{-1} & \asymp_d t^{-3/2}e^{-(I_2-I_d)t}\\
\bottomrule
\end{array}
\]
A third cubic, $2m^3-3m^2$, has conditional probability of
order $1/t$. Section~\ref{sec:polynomials} explains the three
different outcomes using the local degree at a critical point.

The survival orders for the first shift also appear in
\cite[Theorem~5]{Ram}. To answer the conditional question we
must account for paths that descend and recover. In higher
degrees even the lowest allowed endpoint carries a positive
fraction of such paths. Corollary~\ref{cor:recovery} constructs
them by decreasing the valuation by one and appending $d$ odd
steps, at a net probability factor of $2^{1-d}$.

The reason for the transition is the cost of an initial run.
Divisibility by $2^k$ supplies $dk$ initial odd steps at a cost of
only $k$ binary digits. On the layer $v_2(m)=k$ these are followed
by a prescribed block of even steps and a uniformly random suffix,
with both runs truncated at the observation time. In degree two the contributions
after a change of measure still decrease geometrically with $k$.
A single fixed $k$ gives both lower bounds. From degree three
onward a different bias equalizes the weights of the relevant
layers. The crossing occurs because
\[
      q_3<63/100<\alpha<2/3<q_2.
\]
For cubes,
$2.015\cdot10^{-6}<I_2-I_3<2.016\cdot10^{-6}$.
The polynomial factors can therefore matter even at long horizons.

\paragraph{Main Theorem II.}
Write $b_t=\lfloor\alpha t\rfloor+1$ and $\ph=b_t-\alpha t$.
The number $\alpha$ is irrational since $2^j$ cannot be a power
of three for $j>0$. Define
\[
 \lambda_d=\frac{\alpha-q_d}{1-q_d},\qquad
 \sigma_d^2=\frac{(1-\alpha)q_d}{(1-q_d)^2}\qquad(d\ge3).
\]
For example, $\lambda_3\simeq0.0026193$ and
$\sigma_3\simeq1.3031$. The center $\lambda_3t$ equals the
fluctuation scale $\sigma_3\sqrt t$ at
$t=(\sigma_3/\lambda_3)^2\simeq2.47\cdot10^5$. This comparison
of scales explains why the small sample in
Proposition~\ref{prop:sample} tests only the finite formulas.

Theorems~\ref{thm:squareprofile} and~\ref{thm:profile} give the
leading factors as functions of $\ph$. In particular, the quantities
\[
      t\,P_2(t)/H_2(t),\qquad P_d(t)/H_d(t)\quad(d\ge3)
\]
track bounded positive increasing functions of this phase, with a
jump at every $\lceil\alpha j\rceil-\alpha j$, $j\ge1$.
The limits along subsequences depend on the side of approach.

The parameter behaves differently in the two regimes as well.
Conditioned on survival, $v_2(m)$ converges in total variation to an
explicit distribution on $3,4,\ldots$ for squares. In higher degrees
\[
      \frac{d\,v_2(m)-\lambda_dt}{\sigma_d\sqrt t}
                  \ \Longrightarrow\ \mathcal N(0,1).
\]
The same normal limit holds conditioned only on the endpoint.
Under each conditioning the valuation and the excess
number of odd steps are asymptotically independent in total
variation (Corollary~\ref{cor:valuation}). For squares, conditioning
only on the endpoint gives a geometric limit starting at zero.
The jump sizes and the sets of subsequential limits are described
separately in Proposition~\ref{prop:atoms} and Corollary~\ref{cor:gaps}.
For each $d\ge2$ every Fourier coefficient of each profile in
\eqref{eq:phaseapprox} is nonzero. The two generating functions
\[
 \sum_{t\ge1}P_d(t)z^t,\qquad
 \sum_{t\ge1}\frac{P_d(t)}{H_d(t)}z^t
\]
have natural boundaries on $|z|=e^{I_d}$ and $|z|=1$, respectively.
For squares the first series converges even on its circle.
Its derivative detects the obstruction to continuation
(Theorem~\ref{thm:boundary} and
Corollaries~\ref{cor:holder}--\ref{cor:conditional-boundary}).

\paragraph{Main Theorem III.}
Let $f\in\Z[X]$ have degree at least two and positive leading
coefficient. A $2$-adic value is admissible if every positive
prefix of its Collatz parity sequence has a fraction of ones
greater than $\alpha$. Assume that some regular parameter has
admissible image and that the limiting odd frequency $\beta_a$
exists at each admissible critical value $f(a)$.
The sampled values are positive for all sufficiently large $t$.
Then $-\log\Prob\{\sigma(f(m))>t\}/t$ has a limit. The limit
is strictly less than $I_2$ exactly when some such critical
point of local degree $\nu_a$ satisfies
\[
 \frac{\log 2}{\nu_a}
    < I_2+(\beta_a-\alpha)\log\frac{\alpha}{1-\alpha}.
\]
Theorem~\ref{thm:general} gives the rate, a stronger comparison
under the strict reverse inequalities, and the alternatives when
no regular parameter has admissible image.

\paragraph{Related work.}
Terras~\cite{Terras} proved that almost all positive integers
have finite stopping time. Inselmann~\cite[Theorem~1.1]{Inselmann}
estimates typical heights on logarithmic time intervals.
Related preprints study first passage on translated intervals
\cite{Weaver}, conditioned parity paths in long excursions
\cite{WW} and stopping on binary Hamming strata \cite{Mahler}.
For polynomial inputs, \cite{Past} studies orbit statistics
beyond the bit length of the parameter.

The valuation decomposition and survival orders for $m^d-1$
occur in \cite[Theorem~5 and Lemmas~6.1--6.2]{Ram}. Complete
residue sampling and Corollary~\ref{cor:actual} identify the
coefficient survival event there with the integer event here.
The proof of Lemma~6.2 in that paper already centers a window
of width of order $\sqrt t$ at $(\alpha-p)t/(\theta-p)$,
takes the lowest admissible endpoint and reads the suffix
backwards. For $\theta=1$ and $p=q_d$ this center is
$\lambda_dt$ in our notation. Section~\ref{sec:profile}
computes the variance and proves a discrete Gaussian
approximation whose total absolute error over the layers
tends to zero.
It retains the strict reverse barrier at each endpoint.
Our unpublished notes of 24 November 2026 contain the valuation
decomposition, the survival orders and the higher-degree survival
phase formula. The proofs below are self-contained on these points.

For periodic surviving centers away from the threshold,
our rate criterion agrees with the comparison in \cite{Ram}. Section~\ref{sec:polynomials}
allows $o(n)$ errors in the prefix counts and treats equality
in the rate criterion. The uniform large-degree result in
\cite[Theorem~5]{Ram} for centers without a limiting frequency
lies outside that criterion.

Our starting question also involves the paths that descend
and then recover. We separate their mass from survival by a
finite argument and resolve both events jointly by valuation
and endpoint. This distinction persists in the limiting laws.
For ordinary fair words, the discussion~\cite[(P3)--(P12)]{Phase}
already gives a rotating survival profile with dense jumps
and considers survival at two different times. The same profile
occurs up to a constant for squares, as we detail after
Proposition~\ref{prop:atoms}.
Our ratios compare two events at the same time. The cancellation
in these ratios gives the covering numbers and empirical laws
of Corollary~\ref{cor:gaps}.

For the ordinary fair-word survival series $\Pi$,
\cite[Section~2]{Fair} gives a natural boundary and radial
derivative limits by differentiating Spitzer's identity.
Proposition~\ref{prop:atoms} identifies the asymptotic ratio
of square survival to fair survival. Thus the two derivative
laws are related by an explicit constant. We derive the limits
directly from the shifted-power profiles, including all
nonresonant directions. For the conditional probabilities the
Fourier coefficients come from the positive jumps alone.
Corollaries~\ref{cor:transfer} and~\ref{cor:poly-boundary}
extend the square result to the second shift and to a class
of polynomial starts.

For positive walks on a translated lattice, Vatutin and
Wachtel~\cite[Theorem~5 and Lemma~16]{VW} give the one-ended
local estimate and the recurrence used in Section~\ref{sec:bridge}.
The lattice bridge estimate in Caravenna and Chaumont
\cite[Hypothesis~2.2 and Proposition~4.1]{CC} assumes an aperiodic
integer-valued increment. Here the centered sums lie in
$\Z-n\alpha$. For this walk, \cite[Lemma~5]{Fourier} gives the
product form for a fixed positive start on the appropriate
lattice and a limiting endpoint away from the ladder atoms.
For a fixed surviving prefix, including the empty one,
\cite[eq.~(15)]{Saved} evaluates the renewal factor at the
actual bounded endpoint, even on approach to an atom. This is
the range needed for each fixed valuation in the square case.
Theorem~\ref{thm:bridge} allows both
positive heights to vary over all bounded compatible pairs,
including pairs arbitrarily close to the barrier. We prove
this estimate directly. A finite split at
the minimum gives the constant explicitly and resolves the
strict inequalities.

\paragraph{Reading guide.}
Sections~\ref{sec:finite} and~\ref{sec:transition} give an
elementary proof of Main Theorem I. For the leading factors,
Sections~\ref{sec:bridge} and~\ref{sec:profile} treat the two
regimes independently before the conditional laws in
Section~\ref{sec:oscillations}. For the polynomial criterion,
the key inputs are the parity correspondence, the finite path
bounds, the positive bridge and the fixed-prefix estimate in
Section~\ref{sec:shift}. Section~\ref{sec:polynomials} returns
to the three cubics and explains why the third one behaves
like a square.

\section{Parity Words and Arithmetic Sampling}\label{sec:finite}

Let $t\ge0$ and $d\ge1$. We count parity words for $m^d-1$
using the complete residue system $\B_t$ modulo $2^t$.

The word $\bits_t(y)\in\word_t=\{0,1\}^t$ records the parities of
$T^i y$ for $0\le i<t$ in that order. The set $\word_0$ consists
of the empty word.
Write $v_2(u)$ for the exponent of two in a positive integer $u$.

For $d\ge1$ define
\[
 r=r_d=\begin{cases}
 1,& d\ \text{odd},\\
 2+v_2(d),& d\ \text{even},
 \end{cases}\qquad
 L=\lceil t/d\rceil,\qquad n_k=\max\{t-dk-r,0\}.
\]
For $b\in\word_{n_k}$ let $W_k(b)$ be the first $t$ letters
of $1^{dk}0^r b$. Put $w(m)=\bits_t(m^d-1)$.

\begin{theorem}[Finite parity law]\label{thm:law}
For $d\ge1$, $t\ge0$ and any $g\colon\word_t\to\N$,
\begin{equation}\label{eq:law}
 \sum_{m\in\B_t}g(w(m))=
 \sum_{k=0}^{L-1}2^{t-k-1-n_k}
       \sum_{b\in\word_{n_k}}g(W_k(b))
 +2^{t-L}g(1^t).
\end{equation}
\end{theorem}

Equivalently, put mass $2^{-k-1}$ on each $k<L$ and mass
$2^{-L}$ on the all-odd word. Given $k<L$, choose the suffix
uniformly from $\word_{n_k}$ and use $W_k(b)$. These are the probabilities
of a geometric variable of parameter $1/2$ with all choices $k\ge L$
combined. The convention includes $dk<t<dk+r$, when the word ends
during the zero run. This is the finite form of the shell law
in \cite[Lemma~6.1]{Ram}. We prove the integer multiplicities
in Subsection~\ref{sec:law}.

\subsection{Reading actual descent from a word}

For a word $w$ write $s_j(w)$
for the number of ones in its first $j$ letters, and abbreviate the
corresponding count for the orbit by $s_j(y)$. Our two tests are
\begin{align*}
 A(w)&:\quad 3^{s_j(w)}>2^j\quad(1\le j\le t),\\
 E(w)&:\quad 3^{s_t(w)}>2^t .
\end{align*}

\begin{lemma}[The affine offset]\label{lem:offset}
For $y,j\in\N$,
\[
 2^j T^j y=3^{s_j(y)}y+C_j,\qquad 0\le C_j\le 3^j-2^j.
\]
If $y>3^t-2^t$, the sign of $T^j y-y$ equals the nonzero sign
of $3^{s_j(y)}-2^j$ for $1\le j\le t$.
\end{lemma}
\begin{proof}
Start with $C_0=0$. At an even input the offset is unchanged and
at an odd input it becomes $3C_j+2^j$. These rules prove the
formula and its bound by induction. The upper bound increases with
$j$, so $C_j<y$ throughout the stated interval. If the multiplier
exceeds one, nonnegativity of $C_j$ gives the sign. In the other
case the deficit $2^j-3^{s_j(y)}$ is at least one, so the offset
cannot compensate for the loss of $y$. Equality between the two
powers is excluded by parity.
\end{proof}

\begin{corollary}[The two events]\label{cor:actual}
For $d\ge2$, $t\ge1$, $m\in\B_t$ and $y=m^d-1$,
\[
 \sigma(y)>t\ \Longleftrightarrow\ A(w(m)),\qquad
 T^t y>y\ \Longleftrightarrow\ E(w(m)).
\]
The first event implies the second.
\end{corollary}
\begin{proof}
Here $y\ge4^t-1>3^t-2^t$. Apply Lemma~\ref{lem:offset} at
every positive prefix. It excludes returns to $y$ within the
window, so weak survival of the actual orbit becomes strict in
the word test.
\end{proof}

We shall use the same reduction for $y=f(m)$, where $f\in\Z[X]$
has degree at least two and positive leading coefficient. Uniformly
on $\B_t$, $f(m)\gg_f 4^t$, so the reduction holds for all
sufficiently large $t$. In particular no expansion rate for an
infinite Collatz orbit is assumed.

\subsection{From progressions to fair suffixes}\label{sec:law}

We recall the finite parity correspondence \cite{Terras} and
its interpretation on $\Ztwo$ \cite{BL}.

\begin{lemma}[Parity correspondence]\label{lem:parity}
The words $\bits_n(x)$ and $\bits_n(y)$ agree exactly when
$x\equiv y\pmod{2^n}$. Thus the residues modulo $2^n$ and the
words in $\word_n$ are in bijection.
\end{lemma}
\begin{proof}
At length zero both statements hold trivially. At length $n+1$
we need the same initial bit and equality of the next $n$ bits.
For inputs of equal parity the relation $Tx\equiv Ty\pmod{2^n}$
is equivalent to $x\equiv y\pmod{2^{n+1}}$. Indeed, double the
two iterates and cancel the odd factor three in the odd branch.
This proves the equivalence by induction. Both sets have $2^n$
elements, so the induced injection is bijective.
\end{proof}

The bijections are compatible with deleting the last bit and
reducing the modulus. They therefore identify $\Z_2$ with the
space of infinite parity sequences. A uniform residue ball of
depth $n$ fixes the first $n$ parities and leaves every finite
suffix fair. Here a ball of depth $n$ consists of all points in
one residue class modulo $2^n$, and fair means that the bits
are independent with probability $1/2$ of a one. We use this
description in Section~\ref{sec:polynomials}.

Write $e=v_2(d)$ and put $a=1$ for odd $d$ and $a=2$ for even $d$.
Thus $r=a+e$. For odd positive $u$ put
\[
 V(u)=(u^d-1)/2^r .
\]

\begin{lemma}[Precision on one progression]\label{lem:power}
The number $V(u)$ is an integer. For odd $u,v$ congruent modulo
$2^a$ and $n\ge0$,
\[
 V(u)\equiv V(v)\pmod{2^n}
 \quad\Longleftrightarrow\quad u\equiv v\pmod{2^{a+n}}.
\]
In particular for odd positive $c,b$, the map
$i\mapsto V(c(b+2^ai))$ preserves and reflects congruence
modulo $2^n$.
\end{lemma}
\begin{proof}
Write $d=2^e D$ with $D$ odd. For $v>u$ odd, factoring
$v^D-u^D$ leaves an odd cofactor of $v-u$. Likewise the
cofactor of $v+u$ in $v^D+u^D$ is odd. For $e\ge1$ factor
the difference of squares $e$ times. After the first sum
$v^D+u^D$, each further sum of two odd squares is $2$ modulo
four. Thus
\[
 v_2(v^d-u^d)=v_2(v-u)+v_2(v+u)+e-1 \quad(e\ge1).
\]
With $u=1$ this gives at least $e+2$, since one of $v-1,v+1$
is divisible by four. For two distinct inputs in one odd class
modulo four, $v_2(v+u)=1$. In both parities of $d$, dividing
by $2^r$ now gives the asserted congruence. Equal inputs are
immediate, and multiplication by $c$ preserves each precision.
\end{proof}

\begin{lemma}[The forced prefix]\label{lem:prefix}
Let $m=2^k u$ with $u$ odd. The first $dk$ inputs are odd and
\[
 T^{dk}(m^d-1)=(3^k u)^d-1,\qquad
 T^{dk+r}(m^d-1)=V(3^k u).
\]
The $r$ inputs between these two states are even. Thus
$w(m)=W_k(\bits_{n_k}(V(3^k u)))$.
\end{lemma}
\begin{proof}
Starting from $2^q M-1$ with $M>0$, induction gives
\[
 T^j(2^q M-1)+1=2^{q-j}3^j M\qquad(0\le j\le q).
\]
The right side is even for $j<q$, so the next input is odd
and $T(x)+1=3(x+1)/2$ applies. Set $q=dk$, $M=u^d$.
Lemma~\ref{lem:power} gives divisibility by $2^r$ at the end
of this run. The next $r$ steps are therefore halvings.
Reading only the first $t$ inputs gives the asserted word,
even if one of the runs is cut short.
\end{proof}

\begin{lemma}[Uniformity on a block of odd inputs]\label{lem:uniform}
Let $b,c$ be odd positive integers and let $i$ run from $0$ to
$2^R-1$. Suppose $n=0$ or $n+a\le R+1$. Then each word in
$\word_n$ occurs $2^{R-n}$ times as
$\bits_n(V(c(b+2i)))$.
\end{lemma}
\begin{proof}
There is only one empty word. Otherwise first consider the progression
$b+2^ai$. By Lemmas~\ref{lem:power} and~\ref{lem:parity}, equal
words are equivalent to equal indices modulo $2^n$. The first
$2^n$ indices give a bijection, repeated on each block of that
length. If $a=1$ this already proves the result. If $a=2$, split
the indices by parity. This gives two progressions of step four
starting at $b$ and $b+2$, each of length $2^{R-1}$. Here $R-1\ge n$
and the two equal multiplicities add to $2^{R-n}$.
\end{proof}

\begin{lemma}[Partition of the parameter block]\label{lem:sum}
For each $k<L$ there are $2^{t-k-1}$ parameters with $v_2(m)=k$,
and their suffixes in Lemma~\ref{lem:prefix} are uniform on
$\word_{n_k}$. The other $2^{t-L}$ parameters all give $1^t$.
\end{lemma}
\begin{proof}
The multiples of $2^k$ in $\B_t$ are $2^t+2^ki$ for
$0\le i<2^{t-k}$, when $k\le t$. Splitting the offsets $i$ into
even and odd leaves the multiples of $2^{k+1}$ and, for $k<L$,
the exact shell
\[
 m=2^k(2^{t-k}+1+2i),\qquad 0\le i<2^{t-k-1}.
\]
Use Lemma~\ref{lem:uniform} with $c=3^k$, $b=2^{t-k}+1$,
$R=t-k-1$, $n=n_k$. If $n_k>0$ then
$n_k+a=t-dk-r+a\le t-k$ as required. The remaining multiples
of $2^L$ have at least $dL\ge t$ initial odd steps by the first
formula in the proof of Lemma~\ref{lem:prefix}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:law}]
Sum the statistic over the partition in Lemma~\ref{lem:sum}.
The suffixes in each shell have equal multiplicities, and the
remaining parameters all contribute the same value.
\end{proof}

\subsection{Event counts and an exact recursion}

For any event $D\subseteq\word_t$ let $N(D)$ count the parameters
with $w(m)\in D$ and put $N_k(D)=\#\{b:W_k(b)\in D\}$.

\begin{corollary}[Counts]\label{cor:probability}
The event count is
\[
 N(D)=\sum_{k<L}2^{t-k-1-n_k}N_k(D)
        +2^{t-L}\ind_{\{1^t\in D\}}.
\]
In particular $N(\{1^t\})=2^{t-L}$. For $d\ge2$, $t\ge1$ the
actual survival and endpoint counts are $N(A)$ and $N(E)$
respectively, and $2^{t-L}\le N(A)\le N(E)$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:law} to an indicator. The suffix is recoverable
from $W_k(b)$ by deleting the forced part. Each $k<L$ gives a
zero at index $dk<t$, so the all-odd word occurs only in the
combined last term. It passes both tests since $3^j>2^j$ at
positive times. Use Corollary~\ref{cor:actual}.
\end{proof}

\begin{corollary}[Probabilities]\label{cor:probabilities}
For $m$ uniform in $\B_t$,
\[
 \Prob(w(m)\in D)=
 \sum_{k<L}2^{-k-1}\frac{N_k(D)}{2^{n_k}}
 +2^{-L}\ind_{\{1^t\in D\}} .
\]
For $d\ge2$, $t\ge1$, we have $P_d(t)=\Prob(\sigma(m^d-1)>t)$ and
$0<P_d(t)\le H_d(t)\le1$. Conditional on an endpoint above
the start, the survival probability is $P_d(t)/H_d(t)=N(A)/N(E)$.
\end{corollary}
\begin{proof}
Divide the counts by $|\B_t|=2^t$, using $n_k\le t-k-1$ for
$k<L$. The events are nested and both include the all-odd word.
\end{proof}

A test $G(j,s)$ returns true or false at time $j$ and odd count $s$.
With $n$ free bits left define
\[
 D_G(n,j,s)=
 \begin{cases}
 0,&G(j,s)\text{ fails},\\
 1,&G(j,s)\text{ passes and }n=0,\\
 D_G(n-1,j+1,s+1)+D_G(n-1,j+1,s),
   &G(j,s)\text{ passes and }n>0 .
 \end{cases}
\]

\begin{proposition}[Free suffix recursion]\label{prop:recursion}
Given $q$ ones and $r$ zeros followed by free bits, all cut off at
$t$, put $j_0=\min(t,q+r)$, $s_0=\min(t,q)$. The number of suffixes
passing $G$ at all times from zero to $t$ is zero if
$G(i,\min(i,q))$ fails for some $0\le i\le j_0$. Otherwise it is
$D_G(t-j_0,j_0,s_0)$.
\end{proposition}
\begin{proof}
Through any prefix of length $i$ the count is
$\min(i,q)+s_{\max(i-q-r,0)}(b)$. This follows by adding each
successive bit, with the two changes of rule at $q$ and $q+r$.
Test the forced part directly. For the remaining choices, the test
at the current state must pass and the empty suffix then contributes
one. Every nonempty suffix splits uniquely into its first bit and
the rest. The next count increases by that bit, giving the recursion.
\end{proof}

\begin{corollary}[Computing both numerators]\label{cor:tally}
Let $d\ge2$ and $t\ge1$. Take $G_A(j,s)$ to mean $j=0$ or $3^s>2^j$, and $G_E(j,s)$ to
mean $j\ne t$ or $3^s>2^j$. With $q=dk$ in
Proposition~\ref{prop:recursion} the two outputs are $N_k(A)$ and
$N_k(E)$. Substituting them in Corollary~\ref{cor:probability}
computes both counts with the same last term $2^{t-L}$.
\end{corollary}
\begin{proof}
The tests impose the inequalities at exactly the requested times.
Both tests pass on $1^t$ for $t>0$.
\end{proof}

\begin{proposition}[A finite sample]\label{prop:sample}
For $t=14$ the block has $16\,384$ parameters. The two counts are
\[
\begin{array}{c|rrr}
 d&2&3&4\\ \hline
 N(E)&2572&6269&4120\\
 N(A)&1152&3928&3072
\end{array}
\]
\end{proposition}
\begin{proof}
Use $r_2=3$, $r_3=1$ and $r_4=4$ in the recursion just proved.
For squares, list the contributions for $k=0,\ldots,6$ followed
by the combined tail. For the endpoint and survival they are,
respectively,
\[
 (268,368,464,512,448,256,128,128),\qquad
 (0,0,0,256,384,256,128,128).
\]
Thus $1152$ of the $2572$ parameters ending above their start
have survived.
\end{proof}

\section{The Square--Cube Transition}\label{sec:transition}

The change of measure and the join test are in
Lemmas~\ref{lem:tilt}--\ref{lem:join}. Readers interested in
the joint laws can then use the local and constrained bounds
in Lemmas~\ref{lem:atom} and~\ref{lem:ballot}, and the waiting
time identity in Lemma~\ref{lem:waiting}, before turning to
Sections~\ref{sec:bridge} and~\ref{sec:profile}. The lower
bounds here give a separate elementary proof of the orders and
lead to the recovery construction.

\subsection{Choosing the bias of the suffix}

We return to $d\ge2$ and $t\ge1$. Write $S_j$ for the number
of ones in the first $j$ letters of a word. Taking logarithms
in the two tests of Corollary~\ref{cor:actual} gives
\[
 \safe=\{S_j>\alpha j,\ 1\le j\le t\},\qquad
 \high=\{S_t\ge b_t\}.
\]
Thus $\Prob(\safe)=P_d(t)$ and $\Prob(\high)=H_d(t)$.
We use the distribution of Theorem~\ref{thm:law}.
For comparison with \cite[Section~6]{Ram}, the base-two survival
rates there are $I_2/\log 2$ and $I_d/\log 2$. We treat the
two tests together, retaining the lowest possible endpoint in
the lower bound for higher degrees.

For $1/2<q<1$ put
\[
 B=\frac{1}{2(1-q)},\qquad Z=\frac{1-q}{q},\qquad
 \rho=\frac{(2q)^d}{2},\qquad J(q)=-\log B-\alpha\log Z .
\]
We sometimes write $B(q)$ to display the bias. The value
$q_2=2^{-1/2}$ locates the transition, whereas the bias used
for squares is $\alpha$. The inverse odds satisfy $0<Z<1$.
Our normalization is
$\scl_t=B^t Z^{b_t}$. The dependence on $q$ will be understood.

\begin{lemma}[Two choices of bias]\label{lem:tilt}
We have $Z e^{-tJ(q)}\le\scl_t\le e^{-tJ(q)}$.
For $d=2$ choose $q=\alpha$. Then $J(q)=I_2$ and $0<\rho<1$.
For $d\ge3$ choose $q=q_d$. Then $1/2<q<\alpha$,
$J(q)=I_d$ and $\rho=1$. For $d\ge3$ we have $0<I_d<I_2$
and the identity for $I_2-I_d$ in Theorem~\ref{thm:rates}.
\end{lemma}
\begin{proof}
The scale bounds follow from $0<b_t-\alpha t\le1$.
The comparisons $3^{63}<2^{100}$ and $8<9$ give
$63/100<\alpha<2/3$. Since $(2q_d)^d=2$ and
$(2\cdot63/100)^3>2$, we have $q_d<63/100$ for $d\ge3$.
Also $2\alpha^2<1$. For $0<u,q<1$ write
\[
 D(u,q)=u\log(2q)+(1-u)\log(2(1-q)).
\]
Expansion gives $J(q)=D(\alpha,q)$. In higher degree use
$\log(2q_d)=(\log2)/d$ to obtain $I_d$.
For $q\ne u$, the strict inequality $\log x<x-1$ at $q/u$
and $(1-q)/(1-u)$ gives $D(u,q)<D(u,u)$. In particular,
$D(q,q)>D(q,1/2)=0$ for $q>1/2$. When $1/2<q\le\alpha$,
\[
 J(q)-D(q,q)=(\alpha-q)\log(q/(1-q))\ge0 .
\]
Taking $u=\alpha$ proves the strict upper comparison, and
subtraction gives the stated entropy identity.

For the numerical comparison in the introduction, cubing and
the logarithm series give
$0.629960524<q_3<0.629960526$ and
$0.630929753<\alpha<0.630929755$.
For example, bound $\log y$ for $y=2,3$ by
$2\sum_{i=0}^{19}x^{2i+1}/(2i+1)$ with $x=(y-1)/(y+1)$,
adding at most $2x^{41}/(41(1-x^2))$ for the tail.
In the entropy identity write each term $a\log(a/b)$ as
$a-b+b(x^2/2-x^3/6+E)$ with $x=(a-b)/b$.
The linear terms cancel, and $|E|\le |x|^4/(1-|x|)$.
Substitution of the indicated intervals gives the bounds on
$I_2-I_3$.
\end{proof}

Assume henceforth that $b_t+r\le t$, as holds for all sufficiently
large $t$ at fixed $d$. Let
\[
 K=\lceil b_t/d\rceil,\qquad L_k=t-dk-r\quad(0\le k<K).
\]
All these lengths are positive. For such $k$ and any word event
$U$ let $p_k(U)$ denote the contribution of the layer $k$ to
$\Prob(U)$, including its factor $2^{-k-1}$.

\begin{lemma}[Cutoff]\label{lem:cut}
For either event and in fact for any $U$,
\[
 0\le\Prob(U)-\sum_{k<K}p_k(U)\le 2^{-K}\le\scl_t\rho^K .
\]
\end{lemma}
\begin{proof}
Since $K\le\lceil t/d\rceil$, the sum of all omitted layer masses
is $2^{-K}$, including the all-ones term. The last inequality is
equivalent to $1\le B^t Z^{b_t}(2q)^{dK}$. It follows from
$BZ(2q)=1$, $B,2q>1$ and $b_t\le\min(t,dK)$.
\end{proof}

Under $\Prob_q$ the suffix bits are independent with probability
$q$ of a one. Let $S_i$ now count ones in the first $i$ letters of
this suffix. For $L=L_k$ put
\[
 M_{k,h}(U)=
 \Prob_q\{dk+S_L=b_t+h,\quad 1^{dk}0^r\,w\in U\},
 \qquad C_d(q)=\frac{1}{2B^r}.
\]
Here $w$ is the random suffix. The symbol $U$ always refers to
the full word.

\begin{lemma}[Layer identity]\label{lem:measure}
For $U\subseteq\high$ and $0\le k<K$,
\[
 p_k(U)=\scl_t C_d(q)\rho^k\sum_{h=0}^t Z^h M_{k,h}(U).
\]
\end{lemma}
\begin{proof}
The suffix has probability $\wt_q(w)=q^{S_L}(1-q)^{L-S_L}$.
Direct cancellation yields $B^L Z^{S_L}\wt_q(w)=2^{-L}$.
Substitute $dk+S_L=b_t+h$ and $dk+r+L=t$, then use
$BZ(2q)=1$. The probability $2^{-k-1-L}$ of this word in its
layer becomes $\scl_t C_d(q)\rho^k Z^h\wt_q(w)$. Every word
in this layer belonging to $U$ occurs at exactly one $h$ in the displayed sum.
\end{proof}

\begin{lemma}[The join]\label{lem:join}
Put $a_k=dk-\alpha(dk+r)$, $b=b_t+h-\alpha t$ and
$W_i=S_i-\alpha i$. Then $0<b\le h+1$ and on the event
$dk+S_L=b_t+h$ we have $a_k+W_L=b$.
The full word belongs to $\safe$ precisely when
$a_k+W_i>0$ for $0\le i\le L$.
At the specified endpoint, either of the following suffices
for survival.
\begin{enumerate}
\item $a_k>0$ and $W_i\ge0$ for all $i$,
\item $W_{L-i}-W_L\ge0$ for all $0\le i\le L$.
\end{enumerate}
\end{lemma}
\begin{proof}
During the ones the excess increases. During the prescribed
zeros it decreases to $a_k$, so the test at the join is necessary
and covers the entire forced prefix. Every later height has the
stated form. In the reverse direction it can be written as
$b+W_{L-i}-W_L$.
\end{proof}

\subsection{Finite estimates for binary paths}

In this subsection $0<\theta<1$ is fixed. Write $v=\theta(1-\theta)$,
$X_n=S_n-n\theta$ and $R_n=\sqrt{n+1}$ under $\Prob_\theta$.
We derive the estimates with constants to make their uniformity
in the starting and ending heights explicit.

\paragraph{A point mass from a tail.}

\begin{lemma}[Discrete integration by parts]\label{lem:moments}
For any $f\colon\N\to\R$ and $n\ge0$,
\[
 \E_\theta[X_{n+1} f(S_{n+1})]
  =(n+1)v\,\E_\theta[f(S_n+1)-f(S_n)] .
\]
For $m\ge0$,
\[
 \E_\theta X_m=0,\qquad
 \E_\theta X_m^2=mv,\qquad \E_\theta X_m^4\le3m^2v,
 \qquad
 \frac{v\sqrt m}{8}\le\E_\theta|X_m|\le\sqrt m .
\]
\end{lemma}
\begin{proof}
Condition on the first bit. Its centered contribution to the
left side is $v\,\E_\theta[f(S_n+1)-f(S_n)]$. For the remaining
$n$ centered bits apply induction with $f(\cdot+1)$ and $f$,
averaging with weights $\theta,1-\theta$. This adds $n$ copies
of the same contribution. At $n=0$ the first bit is the entire
word.

Test with $1$, $j-(n+1)\theta$ and $(j-(n+1)\theta)^3$ in turn.
The first two choices give the mean and variance. In the last
case the difference is
$3X_n^2+(3-6\theta)X_n+3\theta^2-3\theta+1$, so
\[
 \E_\theta X_{n+1}^4=(n+1)v(3nv+3\theta^2-3\theta+1)
   \le 3(n+1)^2v .
\]
For $m>0$ set $s=\sqrt m$. The upper bound for the absolute moment
follows from $2s|x|\le x^2+s^2$. For the lower bound use
$4s^2x^2\le 8s^3|x|+x^4$, considering $|x|\le2s$ and $|x|\ge2s$
separately. Taking expectations gives $m^2v\le8s^3\E_\theta|X_m|$.
The assertions for $m=0$ are immediate.
\end{proof}

\begin{lemma}[Local mass]\label{lem:atom}
Let $p_n(j)=\Prob_\theta(S_n=j)$ for $j\ge0$. Then
\[
 p_n(j)R_n\le 1/v .
\]
If $|j-(n+1)\theta|\le C$ and $32C\le vR_n$, then
$p_n(j)R_n\ge1/32$.
\end{lemma}
\begin{proof}
With $f(s)=\ind_{\{s>j\}}$, Lemma~\ref{lem:moments} gives
\[
 (n+1)v p_n(j)=\E_\theta[X_{n+1}\ind_{\{S_{n+1}>j\}}].
\]
Bound the right side by $\E_\theta|X_{n+1}|$ for the upper bound.
For $|y|\le C$ the inequality
$|x|\le2x\ind_{\{x>y\}}-x+2C$ holds on both sides of the
threshold. Use $x=X_{n+1}$ and $y=j-(n+1)\theta$.
Then $vR_n/8\le2(n+1)vp_n(j)+2C$. The hypothesis on $C$
gives the stated lower bound.
\end{proof}

\paragraph{One barrier and two ends.}

\begin{lemma}[One barrier]\label{lem:one}
For $\epsilon=1$ or $-1$ let
$F_n(a)=\Prob_\theta\{a+\epsilon X_i\ge0,\ 0\le i\le n\}$.
For $a\ge0$,
\[
 R_n F_n(a)\le 3(a+1)/v .
\]
\end{lemma}
\begin{proof}
Fix $R\ge1$. For all $-1\le a\le R+1$ we prove by induction
\[
 (n+1)RvF_n(a)\le G_n(a),\qquad
 G_n(a)=(n+1)(a+1)v+(a+1)(R+1-a)R .
\]
For $a<0$ the probability is zero. For $a+1\ge R$ the first
term suffices. On the remaining interval $0\le a<R-1$, the
quadratic term alone is at least $Rv$ when $n=0$.
After one bit the new height $a'$ belongs to $[-1,R+1]$.
Its mean is $a$ and its variance is $v$, so
$\E_\theta G_n(a')=G_n(a)-Rv$. Using
$F_{n+1}(a)=\E_\theta F_n(a')$ and bounding one extra copy
of $F_{n+1}(a)$ by one gives
\[
 (n+2)RvF_{n+1}(a)\le \E_\theta G_n(a')+Rv
   =G_n(a)\le G_{n+1}(a).
\]
Set $R=R_n$ and divide by $R^2$. For $0\le a\le R+1$, use
$R+1-a\le2R$ and $v\le1$. For larger $a$ use $F_n(a)\le1$.
\end{proof}

\begin{lemma}[Constrained endpoint]\label{lem:ballot}
For $a,b\ge0$ and $n\ge0$,
\[
 \Prob_\theta\{a+X_i\ge0\ (0\le i\le n),\ a+X_n=b\}
 \le \frac{72(a+1)(b+1)}{v^3 R_n^3}.
\]
\end{lemma}
\begin{proof}
Take two edge blocks of length $m=\lfloor n/3\rfloor$ and a
middle block of length $\ell=n-2m\ge m$. The first block survives
from $a$. Reading the last block backwards with negated increments
requires survival from $b$. Reversing a word preserves its weight.
By Lemma~\ref{lem:one} these two independent tests cost at most
$3(a+1)/(vR_m)$ and $3(b+1)/(vR_m)$.
For fixed edge words at most one count in the middle can give
the prescribed endpoint. By Lemma~\ref{lem:atom} its probability
is at most $1/(vR_\ell)$, including the case of an impossible
endpoint. Multiplication is justified by the product of the three
word weights. Since $R_n\le2R_m$, the bound follows.
\end{proof}

\paragraph{A lower bound from cyclic readings.}

\begin{lemma}[Number of good starting indices]\label{lem:rot}
Let $Y_0=0,\ldots,Y_n$ be partial sums of increments each at
most one. At least $Y_n$ of the $n$ choices of a cyclic starting
index give nonnegative partial sums throughout, counting indices
even for periodic words.

In particular, consider $Y_i=\epsilon(S_i-\theta i)$ with either
sign. Let $A$ depend only on $S_n$, and suppose $Y_n\ge D$ on
$A$. For any $0<q<1$,
\[
 D\Prob_q(A)\le
 n\Prob_q\{A,\ Y_i\ge0\ (0\le i\le n)\}.
\]
\end{lemma}
\begin{proof}
Let $m=\min_{0\le j\le n}Y_j$ and set $V_n=Y_n+m$.
Scan backwards by $V_i=\min(Y_i,V_{i+1})$. Then $V_0\le m$,
$V_i\le Y_j$ for $i\le j\le n$, and $V_i\le Y_n+m$.
If $V_{i+1}>V_i$ we have $V_i=Y_i$. Starting after the first
$i$ increments, all sums before wrapping are nonnegative since
$Y_j\ge Y_i$ for $j\ge i$. After wrapping, the sums are
$Y_n+Y_j-Y_i\ge0$. Also $V_{i+1}-V_i\le Y_{i+1}-Y_i\le1$
in this case. Hence the number of good starts is at least
$V_n-V_0\ge Y_n$.

On $A$ apply this deterministic bound and sum over words with
weights $\wt_q$. Each rotation permutes the words preserving both
$A$ and their weights. Each starting index therefore gives the
same total mass of good readings.
\end{proof}

\subsection{Squares}

Take $d=2$, $r=3$ and $q=\alpha$ in the layer identity. We
use $v=\alpha(1-\alpha)$ and the notation $R_n=\sqrt{n+1}$.

\begin{lemma}[Geometric weights]\label{lem:geom}
For $0<x<1$, $N\ge0$, let $Q(j)=(j+1)^2$ and
$G(x)=(1+x)/(1-x)^3$. Then
$\sum_{j<N}x^j Q(j)\le G(x)$ and $x^NQ(N)\le G(x)$.
\end{lemma}
\begin{proof}
Put $U_j=x^j((1-x)^2j^2+2(1-x)j+1+x)$. Expansion gives
$U_j-U_{j+1}=(1-x)^3x^jQ(j)$. Telescope and use $U_N\ge0$.
The second claim follows from the first with cutoff $N+1$.
\end{proof}

\begin{proposition}[Square upper bounds]\label{prop:squp}
For $t\ge24$ we have $P_2(t)R_t^3\ll\scl_t$ and
$H_2(t)R_t\ll\scl_t$ with absolute constants.
\end{proposition}
\begin{proof}
The bound $\alpha<2/3$ gives $b_t+3\le t$ and, for $k<K$,
$2k<b_t\le\alpha t+1$. Hence $t+1\le9(L_k+1)$.
For $U=\high$ take $p=1$ and $A=1/v$.
For $U=\safe$ take $p=3$ and $A=288/v^3$. We claim
\[
 M_{k,h}(U)R_{L_k}^p\le A Q(k)Q(h).
\]
For the endpoint the count is prescribed, so
Lemma~\ref{lem:atom} suffices. For survival the mass vanishes
if $a_k\le0$. Otherwise Lemmas~\ref{lem:join} and
\ref{lem:ballot} bound the left side by
$72(2k+1)(h+2)/v^3$. Each linear factor is bounded by twice
the corresponding $Q$.

Replacing $R_{L_k}$ by $R_t$ costs at most $27$. Apply
Lemma~\ref{lem:measure} and sum first over $h$ and then over $k$.
Lemma~\ref{lem:geom} gives the upper bound
\[
 R_t^p\sum_{k<K}p_k(U)
 \le \scl_t\,27 A C_2(q)G(Z)G(\rho).
\]
For the rest, $t<2b_t\le4K$, so
$R_t^p\le(t+1)^2\le16Q(K)$. Lemmas~\ref{lem:cut} and
\ref{lem:geom} give a further $16\scl_tG(\rho)$ at most.
\end{proof}

\begin{proposition}[A common lower layer]\label{prop:sqlo}
For $t\ge24$, $L=t-9$ and $96\le vR_L$ we have
\[
 \min\{P_2(t)R_t^3,H_2(t)R_t\}
 \ \ge\ \scl_t C_2(q)\rho^3 Z^2/32 .
\]
\end{proposition}
\begin{proof}
Take $k=3<K$ and $h=2$. The prefix $1^6 0^3$ ends at height
$6-9\alpha>0$. We need $s=b_t-4$ ones in the suffix.
The bounds $63/100<\alpha<2/3$ give
\[
 s-\alpha L\ge1,\qquad |s-(L+1)\alpha|\le3.
\]
Lemma~\ref{lem:atom} gives $\Prob_q(S_L=s)R_t\ge1/32$,
since $R_t\ge R_L$. Every such suffix has the desired endpoint.
Apply Lemma~\ref{lem:rot} with $D=1$ to $S_i-\alpha i$.
At least a fraction $1/L$ of the mass also has nonnegative
centered sums. With the positive height at the join these words
survive by Lemma~\ref{lem:join}. Use $L\le R_t^2$ and take this
single term in Lemma~\ref{lem:measure}. The size condition holds
eventually since $v>0$ and $L=t-9$.
\end{proof}

\subsection{Higher powers}\label{sec:high}

Take $d\ge3$ and $q=q_d$. We now have $\rho=1$. At fixed
$h$ the required number of zeros in a suffix of length $L_k$ is
$t-r-b_t-h$, independent of $k$. The next identity lets us add
probabilities from these different lengths.

\begin{lemma}[Waiting for a zero]\label{lem:waiting}
Let $0<q<1$, $p=1-q$ and $A_s(n)=\Prob_q(n-S_n=s)$ for
$s,n\ge0$. Then
\[
 p\sum_{n<N}A_s(n)=\Prob_q(N-S_N>s)\le1.
\]
If $N>0$, $c\ge0$ and $s+Nc\le Np$ then
$\sum_{n<N} A_s(n)\ge c$. Also $q^d A_s(n)\le A_s(L)$ for
$n\le L\le n+d$.
\end{lemma}
\begin{proof}
The probability of more than $s$ zeros increases by $pA_s(n)$
when the length changes from $n$ to $n+1$. For the lower bound use
$Np=\E_q(N-S_N)\le s+N\Prob_q(N-S_N>s)$. For the last inequality,
each extra bit can be prescribed to be one at a cost of $q$.
\end{proof}

\begin{proposition}[Higher-degree upper bound]\label{prop:hiup}
If $b_t+r\le t$, then
\[
 H_d(t)\le\scl_t\big(1+C_d(q)G(Z)/(1-q)\big).
\]
\end{proposition}
\begin{proof}
For fixed $h$ sum $M_{k,h}(\high)$ over $k<K$. If $t-r-b_t-h<0$
all terms vanish. Otherwise, since all $L_k$ are distinct,
Lemma~\ref{lem:waiting} bounds the sum by $1/(1-q)$.
Apply the layer identity,
$\sum_{h=0}^t Z^h\le G(Z)$ and the cutoff bound with $\rho=1$.
\end{proof}

For a lower bound on survival we fix $h=0$ and put
$s=t-r-b_t$. We need simultaneously many suffix lengths carrying
the count $s$ and a positive fraction of good reverse readings at
those lengths.

\begin{lemma}[A window of lengths]\label{lem:window}
Put $c=(\alpha-q)/40>0$. If $tc\ge d+r+2$ then $s\ge0$ and
there exists an integer $N>0$ with
\[
 N+d+r\le t,\qquad s+Nc\le N(1-q),\qquad
 (1-\alpha+c)(N+d)\le s .
\]
\end{lemma}
\begin{proof}
Take $N=\lfloor t-10tc\rfloor$. Since $10c\le1/2$ and
$tc\ge2$, this is positive. The first inequality follows from
$10tc\ge d+r$. The bounds on $b_t$ give
\[
 (1-\alpha)t-r-1\le s\le(1-\alpha)t ,
\]
with positive lower bound by $1-\alpha>1/3$ and $tc\ge d+r+2$.
As $t-N<10tc+1$ and $(\alpha-q)t=40tc$, we get
\[
 N(1-q)-s-Nc\ge 40tc-(t-N)-tc>0.
\]
Finally
\[
 s-(1-\alpha+c)(N+d)
 \ge (10tc-d)/3-r-1-tc\ge0 .
\]
\end{proof}

\begin{lemma}[Rounding the lengths]\label{lem:padding}
With the window of Lemma~\ref{lem:window},
\[
 \sum_{k<K}M_{k,0}(\safe)\ge c^2 q^d/d .
\]
\end{lemma}
\begin{proof}
First take a layer with $L=L_k\le N+d$. On the event of exactly
$s$ suffix zeros we have
\[
 \alpha L-S_L=s-(1-\alpha)L\ge cL.
\]
Apply Lemma~\ref{lem:rot} to the increments of
$\alpha i-S_i$ on this event. Reversal preserves the count and
the weight. Thus at least a fraction $c$ of its probability
satisfies the reverse condition of Lemma~\ref{lem:join}.
Every such word has $dk+S_L=b_t$ and survives, so
$M_{k,0}(\safe)\ge c A_s(L)$.

Next consider $s\le n<N$. The integer
\[
 k=\left\lfloor\frac{t-r-n-1}{d}\right\rfloor
\]
satisfies $0\le k<K$ and $n<L_k\le n+d\le N+d$. Indeed the
numerator is nonnegative and $dk<t-r-n\le b_t$.
The strict increase in length avoids landing on the omitted
layer when $n=s$. Fill the difference with ones for the count
estimate, then apply the preceding rotation bound at length $L_k$.
Lemma~\ref{lem:waiting} gives
\[
 c q^d A_s(n)
 \le\sum_{\substack{k<K\\ n<L_k\le n+d}}M_{k,0}(\safe) .
\]
This also holds when $n<s$, since the left side vanishes.
Each fixed $L_k$ occurs for at most $d$ integers $n$. Summing the
inequality over $n<N$ and using $\sum_{n<N}A_s(n)\ge c$ proves
the result.
\end{proof}

\begin{proposition}[Higher-degree lower bound]\label{prop:hilo}
Under the size condition of Lemma~\ref{lem:window},
\[
 P_d(t)\ge \scl_t C_d(q)c^2 q^d/d.
\]
\end{proposition}
\begin{proof}
Keep $h=0$ in every retained layer of Lemma~\ref{lem:measure},
use $\rho=1$, and apply Lemma~\ref{lem:padding}.
\end{proof}

\subsection{Paths that return above the start}

There is extra information in the lower bound just obtained. We
can keep the terminal count unchanged while forcing a descent.

\begin{corollary}[Recovery at the lowest endpoint]\label{cor:recovery}
For fixed $d\ge3$ and all sufficiently large $t$,
\[
 \Prob(\high\setminus\safe,\ S_t=b_t)
 \ \ge\ 2^{1-d}\scl_t C_d(q)c^2 q^d/d ,
\]
where $S_t$ counts ones in the full word.
\end{corollary}
\begin{proof}
Let $E_t$ consist of the surviving pairs $(k,w)$ with $k<K$
and $dk+S_{L_k}(w)=b_t$. The proof of
Proposition~\ref{prop:hilo} gives
$\Prob(E_t)\ge\scl_t C_d(q)c^2 q^d/d$. Every such $k$ is
positive, since $k=0$ forces an even first step. Send
\[
 (k,w)\longmapsto(k-1,w1^d).
\]
The new suffix has length $L_{k-1}=L_k+d$. This map is injective
and the probability of each pair changes from $2^{-k-1-L_k}$
to $2^{-k-L_k-d}$. The terminal excess is still $\ph$. At the
positive time $t-d$, just before the last $d$ ones, the excess is
$\ph-d(1-\alpha)<0$, since $\alpha<2/3$. Thus every image
has descended and then finished above its start. Summing the
new probabilities proves the claim.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:rates}]
For squares combine Propositions~\ref{prop:squp} and
\ref{prop:sqlo}. The inequalities
$\sqrt t\le R_t\le2\sqrt t$ hold for $t\ge1$. For higher degrees
we have $P_d(t)\le H_d(t)$, so Propositions~\ref{prop:hiup}
and~\ref{prop:hilo} bound both probabilities above and below.
All size conditions hold eventually for each fixed degree.
Lemma~\ref{lem:tilt} converts $\scl_t$ to $e^{-I_dt}$ with
constant factors. Dividing by the endpoint probability gives the
claimed orders. Finally Corollary~\ref{cor:recovery} and
Proposition~\ref{prop:hiup} give a positive lower bound, depending
only on $d$, for $1-P_d(t)/H_d(t)$ in higher degrees.
\end{proof}

\section{Positive Bridges and the Square Case}\label{sec:bridge}

To find the leading factor for squares, we need the probability
of a positive path between two bounded heights. The endpoint
can approach an atom of a ladder height distribution arbitrarily
closely. For instance, when the endpoint is $\ph$, the value
$\ph=\lceil t\alpha\rceil-t\alpha$ is itself a possible positive
height at time $t$. A local estimate must retain the strict
boundary even there.

\subsection{A positive path with one prescribed end}

Under $\Prob_\alpha$ let $X_j=S_j-\alpha j$ and
$c_\alpha=(2\pi\alpha(1-\alpha))^{-1/2}$. For either sign define
the masses
\[
 Q_n^\pm(x)=\Prob_\alpha\{\pm X_j>0\ (1\le j\le n),\
                                      \pm X_n=x\},\qquad
 U^\pm(a)=\sum_{n\ge0}\sum_{0\le x<a}Q_n^\pm(x).
\]
Sums over heights run over the support of the indicated masses.
Thus $Q_0^\pm$ has unit mass at zero and $U^\pm(0)=0$.
For $a>0$,
\begin{equation}\label{eq:renewalbound}
                    1\le U^\pm(a)\ll(1+a)^2 .
\end{equation}
Indeed Lemma~\ref{lem:ballot} applies to each mass with initial
height zero, using $1-\alpha$ on the negative side by exchanging
the bits. At each time the possible heights have spacing one.

Write $p_n^\pm$ for the unrestricted mass function of $\pm X_n$.
In the next argument positive means strictly positive at every
nonempty prefix. Write $s(w)$ for the final height of a word,
with the chosen sign.

\begin{lemma}[A marked step]\label{lem:marked}
For either sign, $n\ge1$ and $x>0$,
\begin{equation}\label{eq:wh}
      n Q_n^\pm(x)=\sum_{j=0}^{n-1}\sum_{0\le u<x}
                              Q_j^\pm(u)p_{n-j}^\pm(x-u).
\end{equation}
\end{lemma}
\begin{proof}
Every word splits uniquely as $dp$ at its minimum, including
time zero as a possible minimum. Every nonempty suffix of $d$
has negative height and $p$ is positive. These two properties
also characterize the split. Uniqueness holds because no
nonempty interval of increments can sum to zero.

Mark one of the $n$ steps of a positive word of height $x$.
Let $a$ end with the marked step and split the remainder as $dp$.
Send the marked word to the ordered pair
\[
                   (a,dp)\longmapsto(da,p).
\]
The first word has $s(da)=s(ad)>0$, and the second is positive.
Conversely, given any word of positive final height and a
positive second word $p$, split the first at its minimum as $da$.
Here $a$ is positive and nonempty since $s(d)\le0$.
The word $adp$ is positive. Indeed it is positive up to the mark
at the end of $a$, and its minimum from the mark onwards is
$s(ad)>0$. Both constructions recover the indicated minimum
splits, so they are inverse even for empty $d$ or $p$.

This permutation of letters preserves the Bernoulli weight.
Grouping the pairs by the length $j$ and height $u$ of $p$ proves
the recurrence. This is the shifted-lattice recurrence in
\cite[eqs.~(42)--(43)]{VW}. See also Denisov, Tarasov and
Wachtel~\cite[eq.~(44)]{DTW} for the integer lattice.
A related weighted survival identity is used in
\cite[Lemma~6]{WW} to control the endpoint of a long excursion.
\end{proof}

\begin{lemma}[Local mass at a bounded displacement]\label{lem:stirling}
For fixed $A>0$ and $N\to\infty$,
$\sqrt{N+1}\,p_N^\pm(w)=c_\alpha+o_A(1)$ uniformly for
$|w|\le A$ in the corresponding lattice $\Z\mp N\alpha$.
\end{lemma}
\begin{proof}
Put $q=\alpha$, $k=Nq\pm w$ and $l=N-k$. For large $N$ both $k$ and $l$
are positive integers. Stirling's formula applied to the three
factorials gives, uniformly since $k/N\to q$ and $l/N\to1-q$,
\[
 \binom Nk q^k(1-q)^l=(1+o(1))
          \sqrt{\frac{N}{2\pi k l}}\,R,\qquad
 R=\left(\frac{Nq}k\right)^k\left(\frac{N(1-q)}l\right)^l.
\]
The bounds $1-1/u\le\log u\le u-1$ for $u>0$ give
\[
          -\frac{(k-Nq)^2}{Nq(1-q)}\le\log R\le0.
\]
This proves the estimate.
\end{proof}

We include a proof of the bounded-height case of
\cite[Theorem~5]{VW}. Their strict ladder renewal function
agrees with $U^\pm$ for the corresponding sign, since reversing
a word turns positivity into a strict record at its last step.

\begin{lemma}[One positive end]\label{lem:positive}
As $n\to\infty$, for either sign and each fixed $A>0$,
\[
 n^{3/2}Q_n^\pm(x)=c_\alpha U^\pm(x)+o_A(1)
\]
uniformly for $0<x\le A$ with $x\in\Z\mp n\alpha$.
\end{lemma}
\begin{proof}
We give the positive case and write $p_n=p_n^+$. Multiply~\eqref{eq:wh} by $R_n$.
We may include $j=n$ since $p_0(x-u)=0$ for $u<x$.

For $2j\le n$ and each fixed $j$, we have $u+\alpha j$ integral,
so $x-u$ is compatible at time $n-j$. Lemma~\ref{lem:stirling}
and $R_n/R_{n-j}\to1$ give $R_np_{n-j}(x-u)=c_\alpha+o_A(1)$
uniformly for the retained heights. There are at most $1+A$
such heights at each time. By Lemmas~\ref{lem:atom}
and~\ref{lem:ballot}, the total at each $j$, and also the
corresponding contribution to $c_\alpha U^+(x)$, are
$O_A(R_j^{-3})$. This summable majorant allows us to sum the
errors, by truncating at a fixed $j$ and then removing the
truncation.

For the other half put $\ell=n-j$, so $2\ell<n$. At each
$\ell$ the scaled contribution is
\[
       \ll_A\frac{R_n}{R_{n-\ell}^3R_\ell}
       \ll_A\frac{1}{(n-\ell+1)R_\ell}\ll_A R_\ell^{-3}.
\]
It tends to zero for each fixed $\ell$, uniformly in $x$.
Again sum by domination. This proves the claim with $nR_n$ on
the left. Since $U^+$ is bounded on the interval, replacing
$nR_n$ by $n^{3/2}$ or $R_n^3$ makes a uniform $o_A(1)$ change.
The same proof works with signs reversed.
\end{proof}

\subsection{Two moving ends}

\begin{theorem}[A bounded bridge]\label{thm:bridge}
Let
\[
 K_n(a,b)=\Prob_\alpha\{a+X_j>0\ (0\le j\le n),\ a+X_n=b\}.
\]
For fixed $A>0$, uniformly over $0<a,b\le A$ with
$b-a\in\Z-n\alpha$,
\begin{equation}\label{eq:bridge}
            n^{3/2}K_n(a,b)=c_\alpha U^-(a)U^+(b)+o_A(1).
\end{equation}
\end{theorem}
\begin{proof}
Split at the minimum of height $y$. Read the initial segment
backwards and reverse the sign of its increments. This gives
a positive path ending at $a-y$, while the remaining positive
path ends at $b-y$. The correspondence preserves weights, so
\[
 K_n(a,b)=\sum_{j=0}^n\sum_{0<y\le\min(a,b)}
                       Q_j^-(a-y)Q_{n-j}^+(b-y).
\]
Multiply by $R_n^3=(n+1)^{3/2}$ and split the sum into
$2j\le n$ and $2\ell<n$ with $\ell=n-j$. Write $U_{<k}^\pm$
for the renewal functions restricted to times below $k$.
Truncation gives an error $O_A(k^{-1/2})$ uniformly on $[0,A]$
by Lemma~\ref{lem:ballot}, since there are at most $1+A$ heights
per time in this range and $\sum_{j\ge k}R_j^{-3}\ll k^{-1/2}$.
Extend all renewal functions by zero at nonpositive arguments.

For the first half write $u=a-y$. The other height $b-a+u$ is
compatible at time $n-j$. When this height is nonpositive its
mass is zero for $n-j>0$. For fixed $j$, Lemma~\ref{lem:positive}
and $R_n/R_{n-j}\to1$ allow us to replace the scaled second factor
by $c_\alpha U^+_{<\lceil n/2\rceil}(b-a+u)$ with uniform
$o_A(1)$ error. Both before and after replacement the sum at $j$
is $O_A(R_j^{-3})$, by the ballot bound and~\eqref{eq:renewalbound}.
As above, this summable bound allows the replacement in the
whole half. Its contribution is therefore, up to $o_A(1)$,
\[
 c_\alpha\sum_{2j\le n}\sum_{0\le u<a}Q_j^-(u)
               \sum_{2\ell<n}\ \sum_{\substack{0\le v<b\\b-v>a-u}}
                                     Q_\ell^+(v).
\]
Applying the same argument to the other half reverses the
strict inequality to $b-v<a-u$. In both sums the common
index set before imposing either inequality is
\[
 \{(j,u):2j\le n,\ 0\le u<a\}
 \ \times\ \{(\ell,v):2\ell<n,\ 0\le v<b\},
\]
with $u,v$ on their respective lattices. Equality would imply
\[
 b-a=v-u\in\Z-(j+\ell)\alpha,
\]
forcing $j+\ell=n$ by irrationality, whereas $j+\ell<n$ here.
The two sums thus give the product
$c_\alpha U^-_{<\lfloor n/2\rfloor+1}(a)
U^+_{<\lceil n/2\rceil}(b)$ exactly. Remove the truncations
and replace $R_n^3$ by $n^{3/2}$. The exclusion of equality
uses no lower bound on the distance between the two heights.
\end{proof}

\subsection{The two profiles for squares}\label{sec:squareprofile}

For $U=\safe,\high$, define a joint mass on $\N^2$ by
\[
 \mass_{U,t}(k,h)=\Prob\{U,\ v_2(m)=k,\ s_t(m^d-1)=b_t+h\}.
\]
Its total is $P_d(t)$ or $H_d(t)$ respectively. In this and the
next section $o_{\ell^1}(1)$ means an array whose sum of absolute
values over all $k,h\ge0$ tends to zero. Thus we can sum the
formulas or condition on either event. We keep $Z,\rho,B$ from
Lemma~\ref{lem:tilt} and write
\[
       \scl_t=e^{-I_dt} Z^{\ph},\qquad 0<\ph<1
\]
at the bias appropriate to $d$.

\begin{lemma}[Large valuations for squares]\label{lem:squaretail}
Let $d=2$, $q=\alpha$, $t\ge24$, $k\ge K$. Set $p=1$ for
$U=\high$ and $p=3$ for $U=\safe$. For both events we have
\[
 t^{p/2}e^{I_2t}\mass_{U,t}(k,h)
 \le 256\,\rho^k\frac{(k+1)^4}{(h+1)^2}.
\]
\end{lemma}
\begin{proof}
The probability of a single valuation is $2^{-k-1}$ for $k<t$,
$2^{-t}$ for $k=t$ and zero thereafter. This counts $m=2^t$
at its actual valuation, even when its word coincides with the
words of other layers. By the proof of Lemma~\ref{lem:cut},
$2^{-k}\le\scl_t\rho^k$ since $b_t\le2k$. In a nonempty cell
$h\le t$ and $\alpha t<b_t\le2k$, so $t+1\le4(k+1)$.
Now $t^{p/2}\le16(k+1)^2$ and
$(h+1)^2\le16(k+1)^2$. Use $Z^{\ph}\le1$.
\end{proof}

\begin{theorem}[Square profiles, Main Theorem II(a)]\label{thm:squareprofile}
Take $d=2$, $q=\alpha$, $a_k=2k-\alpha(2k+3)$ and
$D_2=c_\alpha C_2(\alpha)$. Put $U^-(a)=0$ for $a\le0$. Then
\begin{align}
 t^{1/2}e^{I_2t}\mass_{\high,t}(k,h)
   &=D_2\rho^k Z^{h+\ph}+o_{\ell^1}(1),\label{eq:sqh}\\
 t^{3/2}e^{I_2t}\mass_{\safe,t}(k,h)
   &=D_2\rho^k U^-(a_k) Z^{h+\ph} U^+(h+\ph)
                                      +o_{\ell^1}(1).\label{eq:sqp}
\end{align}
In particular, with $A_2=\sum_{k\ge3}\rho^k U^-(a_k)$,
\begin{align}
 t^{1/2}e^{I_2t}H_2(t)
      &=\frac{D_2 Z^{\ph}}{(1-\rho)(1-Z)}+o(1),\label{eq:sh}\\
 t^{3/2}e^{I_2t}P_2(t)
      &=D_2 A_2\sum_{h\ge0} Z^{h+\ph} U^+(h+\ph)+o(1).\label{eq:sp}
\end{align}
\end{theorem}
\begin{proof}
For fixed $k,h$ use Lemma~\ref{lem:measure} term by term.
For large $t$ the suffix has length $L=t-2k-3$ and must go from
$a_k$ to $b=h+\ph$. The required displacement
$b-a_k=b_t+h-2k-\alpha L$ is compatible. For the endpoint, the
unrestricted mass times $\sqrt L$ is $c_\alpha+o(1)$ by the
binomial estimate in Lemma~\ref{lem:stirling}. By
Lemma~\ref{lem:join} survival requires $a_k>0$, equivalently
$k\ge3$, since $4/7<\alpha<2/3$. For these $k$ its tilted
mass at the prescribed endpoint is exactly $K_L(a_k,b)$.
For $k<3$ both the survival mass and $U^-(a_k)$ vanish.
Apply Theorem~\ref{thm:bridge} and $L/t\to1$.

For all retained indices $k<K$, the estimates in the proof of
Proposition~\ref{prop:squp} bound both scaled arrays by
a constant times $\rho^k Z^h(k+1)^2(h+1)^2$. The proposed main
terms satisfy the same bound by~\eqref{eq:renewalbound}. For
$k\ge K$ use Lemma~\ref{lem:squaretail}. Both majorants are
summable over the full quadrant. Dominated convergence applied to
the absolute cell errors proves the two joint estimates. Summing
the products, using $U^-(a_k)=0$ for $k<3$, gives the last two
formulas.
\end{proof}

The factor $U^+(h+\ph)$ records the cost of the last part of
the path. The other factor $U^-(a_k)$ gives a bias on the
initial valuation which remains after summing over endpoints.

\section{Reversed Walks and Higher Powers}\label{sec:profile}

For a fixed excess $h$ the suffix must contain exactly
$s=t-r-b_t-h$ zeros, independently of $k$. This allows us to
study the distribution of its length before testing survival.
We shall then read the suffix backwards, starting at its specified
terminal height.

Fix $d\ge3$ and write $q=q_d$, $p=1-q$, $Z=p/q$, $\rho=1$,
$\lambda=\lambda_d$ and $\sigma=\sigma_d$. Let
\[
 \phi(x)=\frac{e^{-x^2/2}}{\sqrt{2\pi}},\quad
 G_t(k)=\frac{d}{\sigma\sqrt{t}}\,
          \phi\left(\frac{dk-\lambda t}{\sigma\sqrt t}\right)
             \quad(k\ge0),\qquad K_d=\frac{(2p)^{r-1}}d .
\]

\subsection{A local estimate and an absolute error}

\begin{lemma}[Moving binomial mass]\label{lem:movingbin}
Let $0<\theta<1$, $v=\theta(1-\theta)$ and $N\to\infty$.
If $(j-N\theta)/\sqrt N\to x$ for integer counts $j$, then
\[
       \sqrt{N+1}\Prob_\theta(S_N=j)\longrightarrow
                            \frac{1}{\sqrt v}\phi(x/\sqrt v).
\]
\end{lemma}
\begin{proof}
Use the Stirling factors of Lemma~\ref{lem:stirling} with
$k=j$, $l=N-j$ and bias $\theta$. We have $k/N\to\theta$ and
$l/N\to1-\theta$, so it remains to evaluate $R$.
Put $a=(k-N\theta)/(N\theta)$. The first logarithmic term, after
adding $k-N\theta$, is
\[
 k\log(N\theta/k)+k-N\theta
      =N\theta\{a-(1+a)\log(1+a)\}.
\]
The braces are $a^2(-1/2+o(1))$ at zero, by the series for
$\log(1+a)$ with error at most $|a|^3/(1-|a|)$ after two terms.
This identity includes $a=0$. The modified term therefore tends
to $-x^2/(2\theta)$. Apply the same calculation to the other
count. The added terms cancel, giving $\log R\to-x^2/(2v)$.
\end{proof}

We will pass from a local limit to an estimate summed over
all positions. For a nonnegative summable array $a_t(j)$, $j\ge0$, and
numbers $c=c_t$, $w=w_t>0$, put
\[
  H_t[a](x)=
  \begin{cases}
   w a_t(\lfloor c+wx\rfloor),& c+wx\ge0,\\
   0,& c+wx<0 .
  \end{cases}
\]
The integral of this function is $\sum_j a_t(j)$, since each
bin has length $1/w$. The same identity holds for the absolute
difference of two arrays.

\begin{lemma}[Normal approximation on a lattice]\label{lem:mesh}
Let $w\to\infty$, $c/w\to\infty$ and $g_t(j)=w^{-1}\phi((j-c)/w)$.
For every bounded continuous $f$,
\[
 \sum_{j\ge0}g_t(j)f((j-c)/w)\longrightarrow\int_{\R}\phi(x)f(x)\,dx .
\]
The mass outside any ranges $|j-c|\le wM_t$ with $M_t\to\infty$
tends to zero. If $a_t\ge0$ has sum at most one and
$H_t[a](x)\to\phi(x)$ for each fixed $x$, then
$\sum_j|a_t(j)-g_t(j)|\to0$.
\end{lemma}
\begin{proof}
For fixed $x$, eventually the sampled point
$y=(\lfloor c+wx\rfloor-c)/w$ satisfies $|x-y|\le1/w$.
Once $w\ge1$, $H_t[g]$ is bounded by
$(2\pi)^{-1/2}\exp(1/2-x^2/4)$, using $2y^2\ge x^2-2$ in
each occupied bin. Dominated convergence gives the first
assertion, the total mass $1+o(1)$, and the tail assertion by
using the indicator of $|y|>M_t$. Finally
$\min(H_t[a],H_t[g])$ has the same majorant and tends to $\phi$.
Its integral tends to one. Subtracting twice the overlap from
the sum of the masses proves the last assertion.
\end{proof}

For each fixed integer $b\ge0$ let $L_k(b)=t-dk-b$ for $k<K$. The
length is positive for all sufficiently large $t$.
Extend all arrays of probabilities indexed by these lengths
by zero for $k\ge K$. With $A_s$ as in Lemma~\ref{lem:waiting},
write
\[
                   g_t^*(k)=G_t(k)/(dp).
\]

\begin{lemma}[Lengths at a given endpoint]\label{lem:lengths}
If $s=(1-\alpha)t+o(\sqrt t)$ is integral, then
\begin{equation}\label{eq:masslength}
       A_s(L_k(b))=g_t^*(k)+o_{\ell^1(k)}(1).
\end{equation}
The total with $|dk-\lambda t|>\sqrt t\log t$ is $o(1)$.
In particular the estimate applies to $b=r$, $s=t-r-b_t-h$
and any fixed integer change of that count.
\end{lemma}
\begin{proof}
First use \emph{all} integer run lengths $0\le m<b_t$.
At $L=t-m-b$ put $a_t(m)=pA_s(L)$, taking zero elsewhere.
These lengths are distinct. By Lemma~\ref{lem:waiting},
$\sum_m a_t(m)\le1$. For fixed $x$, take
$m=\lfloor\lambda t+\sigma\sqrt t\,x\rfloor$. Since
$0<\lambda<\alpha$, this index is retained for large $t$.
The identities
\[
 (1-\lambda)p=1-\alpha,\qquad p\sigma=\sqrt{(1-\lambda)pq}
\]
give
\[
 L/t\to1-\lambda,\qquad (s-pL)/\sqrt L\to\sqrt{pq}\,x.
\]
Apply Lemma~\ref{lem:movingbin} to the zero count at bias $p$.
We obtain $\sigma\sqrt t\,a_t(m)\to\phi(x)$.
Lemma~\ref{lem:mesh} with $c=\lambda t$, $w=\sigma\sqrt t$
now gives convergence in the sum of absolute errors. Retain
only $m=dk$, which cannot increase this error, and divide by $p$.
For the last assertion use the same grid lemma at
$c=\lambda t/d$, $w=\sigma\sqrt t/d$ and $M_t=(\log t)/\sigma$.
\end{proof}

\subsection{A strict barrier from the far end}

For independent $q$-bits define
\[
 \psi_q(u)=\lim_{N\to\infty}
 \Prob_q\{S_\ell-\alpha\ell<u\text{ for }0\le\ell\le N\}.
\]
The probabilities decrease with $N$. To interpret the limit in
terms of the maximum, put
\[
 \gamma=\alpha-q,\qquad
 \eta=e^{-\gamma\alpha}(q e^\gamma+p),\qquad R(u)=e^{-\gamma u}.
\]
We have $0<\eta<1$. Indeed the terms of the exponential series
of degree at least two sum to at most $(e-2)\gamma^2<\gamma^2$
for $0<\gamma<1$. Thus $q\gamma^2<\gamma^2$ gives
$q e^\gamma+p<1+\alpha\gamma\le e^{\alpha\gamma}$.
Now $\E_q e^{\gamma(S_\ell-\alpha\ell)}=\eta^\ell$, so
the probability of reaching level zero at any time after $N$
is bounded by $\eta^{N+1}/(1-\eta)$. The walk starts at zero,
so the supremum
$V_q=\sup_{\ell\ge0}(S_\ell-\alpha\ell)$ is attained almost
surely. Consequently $\psi_q(u)=\Prob_q(V_q<u)$, with the same
strict inequality even at atoms. The proof below uses only
finite words and their limits.

Let $C_s(L,u)$ be the probability of exactly $s$ zeros in $L$
letters and $S_\ell-\alpha\ell<u$ for all $0\le\ell\le L$.
As before, set $C_s(L_k(b),u)=0$ when $k\ge K$.
We estimate the sum of the absolute errors in these joint
probabilities, uniformly in the barrier. This permits the
moving choice $u=h+\ph$ without dividing by the probability
of a rare endpoint on any individual layer.

\begin{lemma}[A uniform reverse estimate]\label{lem:reverse}
For fixed nonnegative integers $b,z$ and $t$ sufficiently large,
set $s=t-b_t-z$.
Then
\begin{equation}\label{eq:rev}
 \sup_{u\ge0}\sum_{k\ge0}
     |C_s(L_k(b),u)-g_t^*(k)\psi_q(u)|\longrightarrow0 .
\end{equation}
For the actual suffix at $b=r$, $z=r+h$, the tilted probability
$M_{k,h}(\safe)$ for $k<K$ equals $C_s(L_k(r),h+\ph)$.
\end{lemma}
\begin{proof}
First expose one bit. Write $u_1=u+\alpha-1$, $u_0=u+\alpha$.
For $u>0$ the recursions are
\[
 \begin{aligned}
 C_s(L+1,u)&=qC_s(L,u_1)+pC_{s-1}(L,u_0),\\
 \psi_q(u)&=q\psi_q(u_1)+p\psi_q(u_0).
 \end{aligned}
\]
A subscript $-1$ gives zero. For $u\le0$ both probabilities
vanish. The second identity also follows by taking the limit
in the finite avoidance recursion. The weight satisfies
$qR(u_1)+pR(u_0)=\eta R(u)$.

For every $u\in\R$ and $N,s\ge0$,
\[
  1-\psi_q(u)\le R(u),\qquad
  \sum_{L<N}(A_s(L)-C_s(L,u))\le R(u)/p .
\]
For the first bound, prove the finite version by induction on
length. Use $R(u)\ge1$ for $u\le0$ and the recursion otherwise,
then pass to the limit. For the second bound use induction on
$N$, uniformly in $s,u$. When $u\le0$ use Lemma~\ref{lem:waiting}.
For $u>0$ the summand at $L=0$ is zero. Later differences obey
the same recursion as $C_s$, and the induction hypothesis gives
the bound $\eta R(u)/p$ for their sum.

Denote the sum inside~\eqref{eq:rev} by $D_t(b,z,u)$. The
induction assertion at level $j\ge0$ is that for every fixed
pair $b,z$ and every $\epsilon>0$ there is a time
$T(j,b,z,\epsilon)$ such that for $t\ge T(j,b,z,\epsilon)$
and all real $u$,
\[
          D_t(b,z,u)\le\epsilon+2\eta^j R(u)/p .
\]
For $j=0$, insert $A_s(L_k(b))\psi_q(u)$ between the two
terms. Lemma~\ref{lem:lengths} bounds the total cost of replacing
$g_t^*$ by $A_s$ by $\epsilon$. The remaining cost is at most
the sum of $A_s-C_s$ over the distinct lengths plus
$(1-\psi_q(u))\sum_k A_s(L_k(b))$, bounded by $2R(u)/p$.

For the induction step consider $u>0$, since at $u\le0$ the
error is zero. All retained lengths and $s$ are positive for
large $t$, so the two recursions give
\[
 D_t(b,z,u)\le qD_t(b+1,z,u_1)+pD_t(b+1,z+1,u_0).
\]
The common comparison array $g_t^*$ is independent of $b,z$.
Take the larger of the two time thresholds in the induction
hypothesis and use the identity for $R$. This proves the
estimate at level $j+1$. Given $\epsilon$, first choose $j$
with $2\eta^j/p\le\epsilon$, then take $t\ge T(j,b,z,\epsilon)$.
Since $R(u)\le1$ for $u\ge0$, the supremum in~\eqref{eq:rev}
is at most $2\epsilon$.

Finally let $W_\ell$ count ones in the last $\ell$ letters of
the actual suffix. At the given endpoint, the excess at time
$t-\ell$ equals $h+\ph-(W_\ell-\alpha\ell)$. Thus by
Lemma~\ref{lem:join} survival is equivalent to
\begin{equation}\label{eq:reversed}
             W_\ell-\alpha\ell<h+\ph\quad(0\le\ell\le L_k(r)).
\end{equation}
Reversal preserves the zero count and the Bernoulli weight.
This proves the last assertion and explains the use of a strict
threshold, even arbitrarily close to an atom.
\end{proof}

\subsection{The two profiles for higher powers}

\begin{theorem}[Higher-degree profiles, Main Theorem II(b)]\label{thm:profile}
For every fixed $d\ge3$ we have
\begin{align}
 e^{I_dt}\mass_{\high,t}(k,h)
   &=K_d G_t(k) Z^{h+\ph}+o_{\ell^1}(1),\label{eq:hgh}\\
 e^{I_dt}\mass_{\safe,t}(k,h)
   &=K_d G_t(k) Z^{h+\ph}\psi_q(h+\ph)+o_{\ell^1}(1).
                                                  \label{eq:hgp}
\end{align}
In particular,
\begin{align}
 e^{I_dt}H_d(t)&=K_d\,\frac{Z^{\ph}}{1-Z}+o(1),\label{eq:hh}\\
 e^{I_dt}P_d(t)&=K_d\sum_{h\ge0}Z^{h+\ph}\psi_q(h+\ph)+o(1).
                                                       \label{eq:hp}
\end{align}
\end{theorem}
\begin{proof}
At each fixed $h$, apply Lemma~\ref{lem:lengths} to the endpoint
event and Lemma~\ref{lem:reverse} at $u=h+\ph$ to survival.
The factor from Lemma~\ref{lem:measure} is $C_d(q)Z^{h+\ph}$ after
normalization, and $C_d(q)/(dp)=K_d$. For each $h$ the sum
of the tilted masses over $k<K$ is at most $1/p$ by
Lemma~\ref{lem:waiting}, so $h\ge H$ costs $O_d(Z^H)$.
The omitted layers $k\ge K$ have actual mass at most $2^{-K}$.
Retaining the unused factor of $B$ from Lemma~\ref{lem:cut} gives
\[
 B^{t-b_t}2^{-K}\le \scl_t\rho^K=\scl_t,\qquad
        e^{tI_d}2^{-K}\le B^{-(t-b_t)} .
\]
Indeed $B^{b_t}Z^{b_t}(2q)^{dK}\ge1$. The last bound decreases
exponentially since $B>1$ and $b_t=\alpha t+O(1)$.
In the proposed main terms, the tail $h\ge H$ is $O_d(Z^H)$
because $\sum_kG_t(k)\to1$. For $k\ge K$, the standardized
distance from $\lambda t$ is at least
$(\alpha-\lambda)\sqrt t/\sigma\to\infty$ since $\lambda<\alpha$.
Lemma~\ref{lem:mesh} therefore controls the other tail. This proves the two joint
estimates, and summation gives the profiles.
\end{proof}

\section{Conditional Laws, Oscillations and Natural Boundaries}\label{sec:oscillations}

We first normalize the two joint laws and describe the jumps
that remain in their ratio. The same jump locations govern
the radial limits in the second half of the section. There the
two series behave differently because the survival profile
retains a continuous factor that cancels in the ratio.

\subsection{Valuations and endpoint excesses}

On a countable space total variation distance is half the
$\ell^1$ distance. We use the following facts about nonnegative arrays. Write
$\|f\|_1$ for the sum of absolute values and
$\bar f=f/\|f\|_1$ when $0<\|f\|_1<\infty$.

\begin{lemma}[Conditioning and marginals]\label{lem:condition}
If $f,g$ have finite positive mass and $\|g\|_1\ge b>0$, then
$\|\bar f-\bar g\|_1\le 2\|f-g\|_1/b$.
If a joint probability $w$ with marginals $w_1,w_2$ is within
$\epsilon$ in this norm of a product of probabilities $a\otimes b'$,
then $\|w-w_1\otimes w_2\|_1\le3\epsilon$.
\end{lemma}
\begin{proof}
Multiply the first difference by $\|g\|_1$ to obtain
$f-g+\bar f(\|g\|_1-\|f\|_1)$ and apply the triangle inequality.
Summing over one index contracts the norm, so the two marginal
distances are at most $\epsilon$ each. In the product, changing one
marginal at a time costs exactly the corresponding distance. This
gives the second bound.
\end{proof}

\begin{corollary}[Conditional laws, Main Theorem II(c)]\label{cor:valuation}
For squares, $v_2(m)$ given the endpoint event has limiting
probabilities $(1-\rho)\rho^k$, $k\ge0$. Given survival, its
limiting probabilities are $\rho^k U^-(a_k)/A_2$, $k\ge3$.
Both limits are in total variation.

For each $d\ge3$ and either conditioning, the distribution of
$v_2(m)$ differs by $o(1)$ in total variation from $G_t$ normalized
to have mass one. In particular
\[
 \frac{d\,v_2(m)-\lambda_dt}{\sigma_d\sqrt t}
          \ \Longrightarrow\ \mathcal N(0,1),
 \qquad \frac{d\,v_2(m)}t\ \longrightarrow\ \lambda_d
                              \quad\text{in probability}.
\]
In every case the pair consisting of the valuation and
$s_t(m^d-1)-b_t$ has conditional law within $o(1)$ in total
variation of the product of its conditional marginals.

More explicitly, let $q=\alpha$ for squares and $q=q_d$ in
higher degrees, and put $Z=(1-q)/q$. The conditional law of
the excess differs by $o(1)$ in total variation from
\[
 \begin{cases}
 (1-Z)Z^h &\text{given the endpoint},\\[3pt]
 \displaystyle\frac{Z^h W_d(h+\ph)}
   {\sum_{i\ge0}Z^i W_d(i+\ph)} &\text{given survival},
 \end{cases}
 \qquad h\ge0,
\]
where $W_2=U^+$ and $W_d=\psi_q$ for $d\ge3$.
The second approximation varies with the phase.
\end{corollary}
\begin{proof}
The main terms in Theorems~\ref{thm:squareprofile}
and~\ref{thm:profile} factor in $k,h$ and have total masses
bounded below, by Theorem~\ref{thm:rates}. Apply Lemma~\ref{lem:condition}.
Summing over $k$ and normalizing cancels the common factor
$Z^{\ph}$ in the excess weights. For the endpoint the remaining
weights sum to $1/(1-Z)$. For survival they include $W_d(h+\ph)$.
For squares one can also bound both main terms below using
the single cell $(3,0)$, since $Z^{\ph}\ge Z$ and the two
renewal functions there are at least one. For higher degrees the
term $h=1$ alone contributes at least $K_d Z^2\psi_q(1)$ times
$\sum_k G_t(k)\to1$, with $\psi_q(1)\ge1-e^{-\gamma}>0$
by the proof of Lemma~\ref{lem:reverse}. The conditional
valuation law thus differs from $G_t$ in absolute sum by $o(1)$
even without normalizing $G_t$. Apply Lemma~\ref{lem:mesh} with
$c=\lambda_dt/d$, $w=\sigma_d\sqrt t/d$ to bounded continuous
functions of the standardized variable. For every $\epsilon>0$,
its tail beyond $\epsilon\sqrt t/\sigma_d$ tends to zero, giving
the convergence in probability.
\end{proof}

\subsection{Removing the continuous factor}

Let $q=\alpha$ in degree two and $q=q_d$ otherwise, with $Z=(1-q)/q$.
We use the following constants and measures.
\[
\begin{array}{c|cccc}
 &\gamma_d &\Lambda_d &\chi_d &\mu_d\\ \hline
 d=2 & 3/2 & D_2 A_2 &(1-Z)(1-\rho)A_2 &\sum_{n\ge0}Q_n^+\\[2pt]
 d\ge3 &0 &K_d&1-Z&\operatorname{Law}(V_q)
\end{array}
\]
For $0<v<1$ set
\begin{align}
 F_d(v)&=\chi_d\sum_{h\ge0}Z^h\mu_d([0,h+v)),&
 \osc_d(v)&=(\Lambda_d/\chi_d)Z^v F_d(v),\label{eq:phasefunc}\\
 R_d(t)&=\begin{cases}tP_2(t)/H_2(t),&d=2,\\
                  P_d(t)/H_d(t),&d\ge3.\end{cases}\notag
\end{align}
The main terms of the scaled endpoint probabilities
in~\eqref{eq:sh} and~\eqref{eq:hh} have a uniform positive lower
bound. Thus division gives
\begin{equation}\label{eq:phaseapprox}
 t^{\gamma_d} e^{I_dt}P_d(t)=\osc_d(\ph)+o(1),\qquad
 R_d(t)=F_d(\ph)+o(1).
\end{equation}
Only the first expression retains the factor $Z^{\ph}$.

For any bias $q$ let $Q_{n,q}^+$ be the subprobability measure
of $S_n-\alpha n$ on paths satisfying $S_j>\alpha j$ for
$1\le j\le n$, including the unit atom at zero for $n=0$.
Thus $Q^+_{n,\alpha}=Q_n^+$. Write $\pi_n$ for the total mass of
$Q^+_{n,1/2}$, the probability of a positive fair word. For $n\ge1$
write $u_n=\lceil\alpha n\rceil-\alpha n$.

\begin{proposition}[Atoms and jump sizes]\label{prop:atoms}
With $b_2^*=1$ and $b_d^*=\Prob_q(V_q=0)>0$ in higher degrees,
\[
 \mu_d=b_d^*\sum_{n\ge0}Q_{n,q}^+.
\]
The function $F_d$ is strictly increasing and left continuous.
It has the representation
\begin{equation}\label{eq:jumps}
 F_d(v)=F_d(0+)+\sum_{u_n<v}J_{d,n},\quad
 J_{d,n}=\chi_d b_d^* e^{I_dn} Z^{-u_n}\pi_n
        \asymp_d n^{-3/2}e^{-(I_2-I_d)n}.
\end{equation}
Here $J_{d,n}=F_d(u_n+)-F_d(u_n)$. The precise comparison
with fair words in degree two is
\[
             \frac{P_2(t)}{\pi_t}\longrightarrow
                       \frac{D_2A_2}{c_\alpha}.
\]
\end{proposition}
\begin{proof}
For $d\ge3$ the maximum is almost surely attained at a unique time, by
Section~\ref{sec:profile} and irrationality. If this time is $n$,
the first $n$ increments read backwards have all partial sums
strictly positive. They end at the maximum. The subsequent walk,
relative to its starting point, never exceeds zero. Conversely
these two conditions give a maximum at $n$. Independence proves
the formula, including $n=0$. The probability of an initial zero
and a subsequent maximum below $\alpha$ is at least
$(1-q)(1-e^{-\gamma\alpha})>0$ by Lemma~\ref{lem:reverse}.
This proves positivity of $b_d^*$. In degree two the decomposition
is the definition.

The series in~\eqref{eq:phasefunc} is bounded by
\eqref{eq:renewalbound} in degree two and by a geometric sum
otherwise. The atom at zero gives a uniform positive lower bound.
All other atoms occur at $h+u_n$ with $h\in\N$. For each such
atom the summands indexed above $h$ are constant, those below $h$
vanish, and the summand at $h$ switches on precisely for $v>u_n$.
By nonnegativity we may collect the constant and the jumps
separately. In particular
\[
 F_d(1-)-F_d(0+)=\sum_{n\ge1}J_{d,n},\qquad
 J_{d,n}=\chi_d b_d^*\sum_{h\ge0}Z^h Q^+_{n,q}(\{h+u_n\}).
\]
The phases are distinct by irrationality and dense by the
following elementary argument. Among sufficiently many of them
two are less than $\epsilon$ apart. Taking their index difference
gives a positive index with phase less than $\epsilon$ from zero
or one. Successive multiples of that index, up to the first wrap
around the circle, give a mesh of size at most $\epsilon$. The word
$1^{b_n}0^{n-b_n}$ contributes at $u_n$, so every jump is positive.
The summability of the jumps gives left continuity and the stated
right limits.

A word with $s=b_n+h$ ones has weighted mass
$Z^h q^s(1-q)^{n-s}=(1-q)^n Z^{-b_n}$. There are $2^n \pi_n$
positive words in all. This gives the equality in~\eqref{eq:jumps}.
To estimate $\pi_n$, use the same identity at bias $\alpha$,
with $Z_*=(1-\alpha)/\alpha$. It gives
\[
 \pi_n=e^{-I_2 n} Z_*^{u_n}
       \sum_{h\ge0} Z_*^h Q^+_{n,\alpha}(\{h+u_n\}).
\]
Multiply by $n^{3/2}e^{I_2n}$. For each fixed $h$ apply
Lemma~\ref{lem:positive} at the moving height $h+u_n$.
Lemma~\ref{lem:ballot} and the renewal bound majorize both
scaled summands by a constant times $(1+h)^2 Z_*^h$.
Summing the errors gives
\[
 n^{3/2}e^{I_2n}\pi_n
   =c_\alpha\sum_{h\ge0} Z_*^{h+u_n}U^+(h+u_n)+o(1).
\]
The sum is bounded above and is at least $Z_*$ from $h=0$.
This proves the order in~\eqref{eq:jumps}. Comparison with
\eqref{eq:sp} proves the ratio.
\end{proof}

For comparison with \cite[(P3), (P11)]{Phase}, let $r^*$ be
the representative of $r$ modulo one in $(0,1]$. In the square
case a height $x$ contributes the factor
\[
 \sum_{h\ge0} Z^{h+v}\ind_{\{x<h+v\}}
       =Z^x\,\frac{Z^{(v-x)^*}}{1-Z}.
\]
On $Q_n^+$ we have $x\equiv-\alpha n\bmod 1$.
In the notation of that discussion, $e^{-\kappa\lambda}=Z$
and $Z_n(\kappa)=\int Z^x\,dQ_n^+(x)$. Thus our $\osc_2$
equals their fair-word profile $F_\kappa$ multiplied by
$D_2 A_2/c_\alpha$. The choice $0^*=1$ implements the strict
inequality even when $v$ is a jump point.

\begin{corollary}[Jumps and the mean]\label{cor:jumps}
Both $\osc_d(v)$ and $Z^{-v}\osc_d(v)$ are bounded above and
away from zero and have positive right jumps at every $u_n$.
In particular the two sequences in~\eqref{eq:phaseapprox}
each have distinct subsequential limits. Moreover
\[
 \lim_{N\to\infty}\frac1N\sum_{t=1}^N t^{\gamma_d}e^{I_dt}P_d(t)
 =\frac{\Lambda_d}{\log(1/Z)}\int_{[0,\infty)} Z^x\,d\mu_d(x).
\]
\end{corollary}
\begin{proof}
Multiplication by the continuous positive factor preserves the
jumps. For $t,k\ge1$ the phases $u_t=\ph=\{-\alpha t\}$ satisfy
\[
  \ind_{\{u_{t+k}<u_k\}}=u_t+u_k-u_{t+k}.
\]
Indeed this is the carry in adding two fractional parts.
Averaging for $1\le t\le N$ gives $u_k+O(k/N)$. In a count
below $u_k$ replacing $u_{t+k}$ by $u_t$ costs at most $k/N$.
Squeezing an arbitrary threshold between the dense $u_k$ proves
equidistribution. Thus each jump is approached from both sides.
Step function bounds give convergence to the integral for every
Riemann integrable function of the phase, even though each sampled
phase is itself a jump of $F_d$. A bounded monotone function times a continuous
factor is Riemann integrable here, so the mean equals
\[
 \int_0^1\osc_d(v)\,dv
 = \Lambda_d\int_0^\infty Z^u\mu_d([0,u))\,du
 = \Lambda_d\int_{[0,\infty)}\int_x^\infty Z^u\,du\,d\mu_d(x).
\]
We used nonnegativity to exchange the integrals.
\end{proof}

\subsection{The set of conditional limits}

\begin{corollary}[Covering numbers and empirical law]\label{cor:gaps}
Let $\mathcal K_d$ be the set of all subsequential limits of
$R_d(t)$ as $t\to\infty$. It is compact, perfect and of Lebesgue
measure zero. If $N_\epsilon$ denotes the smallest number of
closed intervals of length $\epsilon$ covering a set, then
\[
 N_\epsilon(\mathcal K_d)\asymp_d
 \begin{cases}
 \epsilon^{-2/3},&d=2,\\
 \log(1/\epsilon),&d\ge3
 \end{cases}
 \qquad(\epsilon\downarrow0).
\]
The box dimensions are therefore $2/3$ and $0$, respectively.
The empirical distributions of $R_d(1),\ldots,R_d(N)$ converge
weakly to a singular continuous probability measure with support
$\mathcal K_d$.
\end{corollary}
\begin{proof}
Equidistribution and left continuity give
$\mathcal K_d=\overline{F_d((0,1))}$ by~\eqref{eq:phaseapprox}.
Every value of $F_d$ is approached by distinct values from the
left. Its bounded range thus has perfect compact closure.
The disjoint open intervals $(F_d(u_n),F_d(u_n+))$ are missing
from that closure. Their lengths sum to its diameter, so the
closure is null.

Each gap longer than $\epsilon$ supplies a left endpoint in
$\mathcal K_d$, and any two such endpoints are more than
$\epsilon$ apart. In the other direction, removing the first
$M$ gaps from the convex hull leaves at most $M+1$ intervals
of total length $\sum_{n>M}J_{d,n}$. Consequently
\[
 \#\{n:J_{d,n}>\epsilon\}\ \le\ N_\epsilon(\mathcal K_d)
 \ \le\ M+1+\epsilon^{-1}\sum_{n>M}J_{d,n}.
\]
In degree two the first $c\epsilon^{-2/3}$ gaps exceed $\epsilon$
for small fixed $c>0$, and the tail is $O(M^{-1/2})$.
Choose $M=\lceil\epsilon^{-2/3}\rceil$. In higher degrees let
$\Delta=I_2-I_d>0$. The first
$\lfloor\log(1/\epsilon)/(2\Delta)\rfloor$ gaps exceed $\epsilon$
for small $\epsilon$, whereas the tail is $O_d(e^{-\Delta M})$.
Take $M=\lceil\log(1/\epsilon)/\Delta\rceil$ for the upper bound.

For any bounded continuous $g$, the function $g\circ F_d$ is
Riemann integrable, since its discontinuities are confined to
the countable jump set. By equidistribution and uniform continuity
of $g$ on a compact interval containing the values under consideration,
\[
 \frac1N\sum_{t=1}^N g(R_d(t))\longrightarrow\int_0^1g(F_d(v))\,dv .
\]
The image of uniform measure has no atoms by strict increase.
Each neighborhood of a value of $F_d$ has a preimage containing
an interval of positive length by left continuity. Its support
is thus exactly $\mathcal K_d$, which is null.
\end{proof}

The covering estimates apply to the conditional ratios after
the common continuous factor cancels. They concern box dimension
and leave the Hausdorff dimension in the square case open.

\subsection{Rotation averages and Abel limits}

Retain $q$ and $Z$ from~\eqref{eq:phasefunc}. Write
$\mathcal R_d=e^{I_d}$, $\zeta_j=e^{2\pi i j\alpha}$,
$w_{d,j}=\mathcal R_d\zeta_j$ and
$\Pi(z)=\sum_{n\ge0}\pi_n z^n$. For an integrable function $G$
on $(0,1)$ use
$\widehat G(j)=\int_0^1G(v)e^{-2\pi i jv}\,dv$.
The distinction between squares and higher powers is visible
even on a single radius. In degree two the factor $t^{-3/2}$
makes the survival series absolutely convergent at its radius
of convergence. One differentiation leaves the weight $t^{-1/2}$.

\begin{lemma}[Three Abel limits]\label{lem:abel}
Suppose $|a_t|\le M$ and $N^{-1}\sum_{t=1}^N a_t\to c$ for
a sequence of complex numbers $a_t$. Then as $r\uparrow1$,
\[
 (1-r)\sum_{t\ge1}a_t r^t\to c,\qquad
 \sqrt{1-r}\sum_{t\ge1}\frac{a_t r^t}{\sqrt t}\to\sqrt\pi\,c,
 \qquad
 \frac{\sum_{t\ge1}a_t r^t/t}{\log(1/(1-r))}\to c .
\]
\end{lemma}
\begin{proof}
For the three decreasing weights $p_t=r^t/t^\eta$,
$\eta=0,1/2,1$, write $E_n=\sum_{t=1}^n(a_t-c)$.
Given $\epsilon>0$, choose $C_\epsilon$ with
$|E_n|\le C_\epsilon+\epsilon n$. Summation by parts gives
\[
 \left|\sum_{t\ge1}p_t(a_t-c)\right|
   \le\sum_{n\ge1}(p_n-p_{n+1})|E_n|
   \le C_\epsilon p_1+\epsilon\sum_{t\ge1}p_t.
\]
The first and last sums of weights are $r/(1-r)$ and
$-\log(1-r)$. For the middle sum let $s=-\log r$.
The decreasing function $x^{-1/2}e^{-sx}$ has integral
$\sqrt{\pi/s}$ over $(0,\infty)$. This exceeds the sum by
at most $\int_0^1 x^{-1/2}\,dx=2$. Now $s\sim1-r$.
\end{proof}

We use the following consequence of equidistribution. If
$a_t=G(\ph)+o(1)$ with $G$ bounded and Riemann integrable,
then for $|\xi|=1$
\[
 \frac1N\sum_{t=1}^N a_t\xi^t\longrightarrow
 \begin{cases}
   \widehat G(j),&\xi=\zeta_j,\ j\in\Z,\\
   0,&\xi\notin\{\zeta_j:j\in\Z\}.
 \end{cases}
\]
Indeed $\zeta_j^t=e^{-2\pi i j\ph}$. In the second case every
trigonometric monomial gives a geometric sum with ratio different
from one. For a trigonometric polynomial $p$, equidistribution
bounds the limiting upper error by $\int_0^1|G-p|$. This can
be made arbitrarily small by approximating first by continuous
periodic functions in $L^1$ and then uniformly by trigonometric
polynomials. Both profiles in~\eqref{eq:phaseapprox} qualify
by Proposition~\ref{prop:atoms}.

\subsection{The survival series and its boundary values}

\begin{theorem}[Natural boundary of the survival series]\label{thm:boundary}
For every fixed $d\ge2$ the series
$\mathcal P_d(z)=\sum_{t\ge1}P_d(t)z^t$ has radius
$\mathcal R_d$ and the circle $|z|=\mathcal R_d$ is a natural
boundary. For $j\in\Z$ put
\begin{equation}\label{eq:radial}
 C_{d,j}=\widehat{\osc_d}(j)
    =\frac{\Lambda_d b_d^*\,\Pi(w_{d,j})}{\log(1/Z)+2\pi i j}.
\end{equation}
Then $|C_{d,j}|\asymp_d(1+|j|)^{-1}$ and
\[
 \begin{aligned}
 (1-r)\mathcal P_d(r w_{d,j})&\longrightarrow C_{d,j}
                                      &&(d\ge3),\\
 \sqrt{1-r}\,\mathcal P_2'(r w_{2,j})&\longrightarrow
                   \frac{\sqrt\pi\,C_{2,j}}{w_{2,j}} .
 \end{aligned}
\]
When $\zeta_j$ is replaced by a unit direction outside the
rotation orbit, both limits are zero. In the interior part of
every neighborhood of every point on the circle, $\mathcal P_d$
is unbounded for $d\ge3$ and $\mathcal P_2'$ is unbounded for
$d=2$. The square series itself converges absolutely and
uniformly on the closed disk.
\end{theorem}
\begin{proof}
The radius and convergence assertions follow from
Theorem~\ref{thm:rates}. For $d\ge3$ and $|z|\ge\mathcal R_d$,
the terms satisfy
$|P_d(t)z^t|\ge c_d(|z|/\mathcal R_d)^t\ge c_d>0$
for all large $t$. This rules out convergence even in the
ordinary order of the partial sums.

\emph{Fourier coefficients.}
On a word of length $n$ with $s$ ones,
\[
 Z^{s-\alpha n}q^s(1-q)^{n-s}
     =(1-q)^n Z^{-\alpha n}=2^{-n}\mathcal R_d^n .
\]
By Proposition~\ref{prop:atoms},
\[
 \int Z^x\,d\mu_d(x)=b_d^*\Pi(\mathcal R_d)<\infty,
\]
since $\pi_n\mathcal R_2^n\asymp n^{-3/2}$ and
$\mathcal R_d\le\mathcal R_2$. This weighted integral suffices
even for the infinite renewal measure $\mu_2$. In
\eqref{eq:phasefunc} expand $\mu_d([0,h+v))$ and set $y=h+v$.
We may integrate in either order, since the inner integral
of the absolute value is $Z^x/\log(1/Z)$. Thus
\begin{align*}
 \widehat{\osc_d}(j)
   &=\Lambda_d\int_{[0,\infty)}\int_x^\infty
               Z^y e^{-2\pi i jy}\,dy\,d\mu_d(x)\\
   &=\frac{\Lambda_d}{\log(1/Z)+2\pi i j}
        \int_{[0,\infty)} Z^x e^{-2\pi i jx}\,d\mu_d(x).
\end{align*}
On $Q_{n,q}^+$ the exponential is $\zeta_j^n$, giving
\eqref{eq:radial} including the empty word. Equivalently, one
can compute at $j\ge0$ and use
$\widehat G(-j)=\overline{\widehat G(j)}$ for each real profile
$G$, together with $\Pi(\overline w)=\overline{\Pi(w)}$.

To see why cancellation is impossible, cut a nonempty positive
fair word at the unique minimum of its heights at strictly
positive times. Let $c_k$ be the probability that a fair word
of length $k\ge1$ is positive and attains this minimum at its
last step. The suffix after the cut is positive relative to
the cut height. Conversely any such first piece and any positive
suffix give exactly this cut. Thus
\[
 \pi_n=\sum_{k=1}^n c_k\pi_{n-k}\quad(n\ge1),\qquad
 \Pi(w)=1+\left(\sum_{k\ge1}c_k w^k\right) \Pi(w).
\]
Both series converge absolutely on $|w|\le\mathcal R_d$ since
$c_k\le\pi_k$. The identity rules out a zero of $\Pi$ there.
Continuity and compactness now bound $|\Pi|$ above and away
from zero throughout the closed disk. This proves the asserted
two-sided bound for $|C_{d,j}|$.

\emph{Radial limits.}
Apply the rotation average above to
$a_t=t^{\gamma_d}\mathcal R_d^t P_d(t)$.
For $d\ge3$ use the first limit of Lemma~\ref{lem:abel}
with $a_t\xi^t$. For $d=2$ put $w=\mathcal R_2\xi$. Inside
the disk, termwise differentiation gives
\[
 rw\,\mathcal P_2'(rw)
      =\sum_{t\ge1}\frac{a_t\xi^t}{\sqrt t}r^t.
\]
The second limit of the lemma gives the result after division
by $rw$. Since the $\zeta_j$ are dense, every boundary
neighborhood contains the endpoint of a radius with a
nonzero limit. Analytic continuation would locally bound both the
function and its derivative, a contradiction.
\end{proof}

For $d\ge3$ the limit at $j=0$ agrees with
Corollary~\ref{cor:jumps}. The reciprocal growth on the
positive real axis in \cite[Section~6]{Ram} is compatible with
a natural boundary. The isolated pole proposed for odd
$d\ge3$ in a comment of 21 December~\cite{Pole} is ruled out
by the dense radial limits. On 22 December the same author
withdrew reliance on the continuation claims, pointing out a
missing uniform estimate for the reversed bridges.
Lemma~\ref{lem:reverse} controls the aggregate error across
layers at every barrier, which suffices for the profile.
For squares, Proposition~\ref{prop:atoms} relates our result
to the fair-word derivative formula in \cite[Section~2]{Fair}.
The comparison is uniform in direction, as we show in
Corollary~\ref{cor:transfer}.

\begin{corollary}[Sharp boundary regularity for squares]\label{cor:holder}
The function $\mathcal P_2$ is $1/2$-H\"older on the closed
disk of radius $\mathcal R_2$. For $w=w_{2,j}$,
\[
 \frac{\mathcal P_2(w)-\mathcal P_2(rw)}{\sqrt{1-r}}
       \longrightarrow 2\sqrt\pi\,C_{2,j}.
\]
In every other direction the limit is zero. On the intersection
of the closed disk with any neighborhood of any boundary point,
no H\"older exponent greater than $1/2$ is possible.
\end{corollary}
\begin{proof}
Integrate $w\mathcal P_2'(sw)$ from $r$ to $1$, using continuity
at the endpoint and Theorem~\ref{thm:boundary}. The error
$o((1-s)^{-1/2})$ integrates to $o(\sqrt{1-r})$. The nonzero
limits at the dense set of points $w_{2,j}$ imply local
optimality.

For $|z|,|w|\le\mathcal R_2$ let $\delta=|z-w|/\mathcal R_2$.
The identity for a difference of powers gives
\[
 |\mathcal P_2(z)-\mathcal P_2(w)|
 \le \sum_{t\ge1}P_2(t)\mathcal R_2^t \min(2,t\delta)
 \ll\sum_{t\ge1}t^{-3/2}\min(2,t\delta)\ll\sqrt\delta .
\]
For $0<\delta<1$ split at $1/\delta$. The remaining cases
are immediate.
\end{proof}

The square-root term describes radial approach. It does not
assert a local expansion through a slit neighborhood, since
even a short adjacent arc contains further singularities.

\subsection{Radial growth of the conditional series}

\begin{corollary}[The conditional probability series]\label{cor:conditional-boundary}
For every $d\ge2$ let
\[
 \mathcal Q_d(z)=\sum_{t\ge1}\frac{P_d(t)}{H_d(t)}z^t,\qquad
 m_d(r)=\begin{cases}
       1/\log(1/(1-r)),&d=2,\\
       1-r,&d\ge3.
       \end{cases}
\]
The unit circle is its circle of convergence and a natural
boundary. For every $j\in\Z$,
\[
 \lim_{r\uparrow1}m_d(r)\mathcal Q_d(r\zeta_j)
       =\widehat F_d(j)\ne0 .
\]
In every other unit direction the limit is zero.
The function is unbounded in the interior part of every
neighborhood of every point on the unit circle.
\end{corollary}
\begin{proof}
The radius follows from Theorem~\ref{thm:rates}.
For $j=0$ the integral of $F_d$ is positive. For $j\ne0$ integrate
the absolutely summable jumps in~\eqref{eq:jumps} to get
\[
 2\pi i j\,\widehat F_d(j)
   =\sum_{n\ge1}J_{d,n}\bigl(e^{-2\pi i j u_n}-1\bigr).
\]
The real parts are nonpositive, and the first is strictly
negative since $J_{d,1}>0$ and $u_1$ is irrational.
Apply the rotation average to $R_d(t)$ in~\eqref{eq:phaseapprox}.
The series uses $R_2(t)/t$ in degree two and $R_d(t)$ otherwise.
The last and first limits of Lemma~\ref{lem:abel}, respectively,
give the asserted limits. Density again rules out continuation.
\end{proof}

\paragraph{Comparison with the right-limit criterion.}
For $d\ge3$ there is also a qualitative route from the profiles
to the two natural boundaries. In the terminology of Breuer
and Simon~\cite[Theorems~2.3 and~3.1]{BS}, a right limit of
a bounded sequence $(a_t)$ is a two-sided sequence
$(\lim_i a_{t_i+k})_{k\in\Z}$ along a common $t_i\to\infty$.
Take $a_t=\mathcal R_d^t P_d(t)$ or $a_t=P_d(t)/H_d(t)$.
Choose subsequences with $\ph$ approaching $u_1$ from opposite
sides. For each fixed $k$ the translated phases approach
$-(1+k)\alpha$ modulo one from the corresponding sides.
The one-sided limits of both profiles exist, including the
two endpoint limits when $k=-1$. At $k=0$ the limits differ
by a nonzero jump. For every $k\le-2$ they agree, since
irrationality excludes both an endpoint and every $u_n$ there.
Thus the two right limits satisfy the general criterion of
\cite{BS}, which gives a strong natural boundary, with
unbounded radial $L^1$ integrals on every open arc of the
unit circle after rescaling. This comparison uses an external
result. Our proofs of
the numbered statements use the explicit radial limits above.
The factor $t^{-3/2}$ in the square survival probability makes
all right limits of $\mathcal R_2^tP_2(t)$ zero.

\section{The Effect of Changing the Shift}\label{sec:shift}

For the start $m^d-2$ with $d\ge2$, the multiplier test applies
since $m^d-2\ge4^t-2>3^t-2^t$ for every $t\ge1$.

Every even parameter fails the first survival test. In odd degree
this leaves exactly the fair-word survival law at each positive
time (Corollary~\ref{cor:odd-fair}). At the endpoint, however,
the even parameters still supply the leading contribution in
higher degrees. The endpoint event has positive probability
for every $t\ge1$. Indeed $m=2^t+1$ gives
$m^d-2\equiv -1\pmod{2^t}$, hence an all-odd word.

\subsection{The second parity law and an endpoint comparison}

\begin{proposition}[A second exact parity law]\label{prop:minusword}
Use the same layers as in Theorem~\ref{thm:law}, putting
$r=r_d$ and $\xi_d=\ind_{\{d\text{ odd}\}}$. Read only the first
$t$ bits of the following words.
\begin{enumerate}
\item On $v_2(m)=0$ the prefix is $1^r$ and the suffix is fair.
\item On $v_2(m)=k\ge1$ the prefix of length $dk+r$ is
\[
 \begin{cases}
   0\,1^{dk-1}\,0,&d\text{ odd},\\
   0\,1^{dk-1}\,0\,1\,0^{r-2},&d\text{ even}.
 \end{cases}
\]
The suffix is fair. The complete prefix has $dk-\xi_d$ ones.
In even degree the two orbits from $m^d-2$ and $m^d-1$ agree
at time $dk+r$ and have taken the same number of odd steps by
then.
\end{enumerate}
Here a fair suffix of length zero is allowed. Layers with
$dk\ge t$ and $k\ge1$ give the same word $0\,1^{t-1}$.
\end{proposition}
\begin{proof}
For odd $m$, $m^d-2=2^r V(m)-1$ in the notation of
Lemma~\ref{lem:power}. The first $r$ inputs are odd, with
state $3^r V(m)-1$ at time $r$. Its residue modulo $2^{t-r}$
when $t>r$ is uniform by Lemmas~\ref{lem:uniform} and
\ref{lem:parity}, since the multiplier $3^r$ is odd.

For $m=2^k u$ with $k\ge1$ and $u$ odd, the first step produces
$2^{dk-1}u^d-1$. The next $dk-1$ inputs are odd. Put
\[
  x=3^{dk-1}u^d-1,\qquad V=V(3^k u),\qquad 3x+2=2^r V .
\]
The state $x$ at time $dk$ is even. In odd degree $r=1$ and
$x/2=(V-1)/3$. This affine change preserves and reflects
congruences between the allowed values modulo every power of two.
In even degree $r\ge3$ and $3x+2$ is divisible by four.
Hence $x/2$ is odd and the next step gives
$(3x+2)/4=2^{r-2}V$. After the indicated zeros the state is
$V$, exactly as in Lemma~\ref{lem:prefix}. The same uniformity
argument as in Lemma~\ref{lem:sum} applies whenever a suffix
remains. Truncation proves the remaining assertions.
\end{proof}

\begin{corollary}[One recursion for the second shift]\label{cor:minuscount}
Let $d\ge2$, $t\ge1$, $r=r_d$, $j_0=\min(t,r)$ and $n=t-j_0$.
With $G_A$ as in Corollary~\ref{cor:tally},
\[
      2^t\Ptwo(t)=2^{t-1-n}D_{G_A}(n,j_0,j_0).
\]
At $t=14$ this gives $2368,734,3600$ for $d=2,3,4$, respectively.
\end{corollary}
\begin{proof}
Only the $2^{t-1}$ odd parameters can survive. For them every
forced input is odd and passes the test. Each of the $2^n$
suffixes occurs equally often. Apply Proposition~\ref{prop:recursion}
with $r_d$ ones and zero prescribed zeros, and substitute the
three values of $r_d$ for the sample.
\end{proof}

\begin{lemma}[Endpoint comparison at finite time]\label{lem:comparison}
Let $O_d(t)$ be the contribution from odd $m$ to $\Htwo(t)$,
including their mass $1/2$. If $b_t+r_d+1\le t$, then
\[
     \Htwo(t)=O_d(t)+
        \sum_{k\ge1}\sum_{h\ge\xi_d}\mass_{\high,t}(k,h).
\]
The array on the right is for the shift by one. The equality
between the even contributions holds separately at each valuation.
\end{lemma}
\begin{proof}
On the layer $1\le k<t$, pair the words in the two distributions
by the free suffix in Theorem~\ref{thm:law} and
Proposition~\ref{prop:minusword}. When $dk+r_d\le t$, the new
word has exactly $\xi_d$ fewer ones than the old word. Hence
the new endpoint test asks for at least $b_t+\xi_d$ ones in
the old word. This comparison of counts does not require that
paired suffixes arise from the same $m$.

If $dk+r_d>t$, the old word has $\min(dk,t)$ ones, and the new
one has at least $\min(dk,t)-1$. Since $dk>t-r_d\ge b_t+1$,
both tests pass. At $k=t$ the single parameter $2^t$ gives
$t$ and $t-1$ ones, respectively, and passes both tests as well.
\end{proof}

\subsection{Fixed prefixes and the two probabilities}

The odd parameters have a fixed initial word. We give the general
calculation since it also applies to polynomial images. Here write
$Z_*=(1-\alpha)/\alpha$ and $B_*=(2(1-\alpha))^{-1}$.

\begin{lemma}[A fixed prefix]\label{lem:fixed}
Prescribe any word of length $n\ge1$ with $w$ ones, followed
by independent fair bits. Consider horizons $t\ge n$.
Put $a=w-\alpha n$ and
$D=c_\alpha Z_*^{-w}B_*^{-n}$. The probability $H(t)$ of
passing the endpoint test satisfies
\begin{equation}\label{eq:fixedhigh}
 t^{1/2}e^{I_2t} H(t)=D\,\frac{Z_*^{\ph}}{1-Z_*}+o(1).
\end{equation}
Call the prefix \emph{viable} if it passes the strict tests
through time $n$. For a viable prefix the survival probability is
given by
\begin{equation}\label{eq:fixedsafe}
 t^{3/2}e^{I_2t} P(t)
    =D U^-(a)\sum_{h\ge0} Z_*^{h+\ph}U^+(h+\ph)+o(1).
\end{equation}
For a nonviable prefix $P(t)=0$ once $t\ge n$.
\end{lemma}
\begin{proof}
The endpoint requires total count $b_t+h$ for some $h\ge0$.
For $t\ge n$ the free suffix has length $L=t-n$. Tilting it
to $\alpha$ gives the factor
\[
 B_*^{t-n}Z_*^{b_t+h-w}
     =e^{-I_2t}Z_*^{-w}B_*^{-n}Z_*^{h+\ph}.
\]
The required displacement is
$(b_t+h-w)-\alpha L=(h+\ph)-a$.
The unrestricted atom in Lemma~\ref{lem:stirling} depends only
on this displacement, even if $a<0$. For survival we first
require viability and then strict positivity from $a$.
Use Theorem~\ref{thm:bridge} for this kernel.
For fixed $n,h$ the two local limits apply at the moving endpoint
and $L/t\to1$.

For $2n\le t$ the probability of the positive bridge, multiplied
by $t^{3/2}$, is $O((n+1)(h+2))$ by Lemma~\ref{lem:ballot}.
Indeed $\sqrt t\le 2\sqrt{L+1}$, $a\le n$ and $h+\ph\le h+1$.
The unrestricted probability times $\sqrt t$ is $O(1)$ by
Lemma~\ref{lem:atom}.
Together with~\eqref{eq:renewalbound} these estimates give
summable bounds after multiplication by $Z_*^h$. This justifies
summing both local estimates.
\end{proof}

\begin{theorem}[Survival and endpoints for the second shift]\label{thm:minus}
For every fixed $d\ge2$ put
$Z_*=(1-\alpha)/\alpha$, $a=r_d(1-\alpha)$ and
$D'_d=c_\alpha(2\alpha)^{r_d}/2$. Then
\begin{equation}\label{eq:minus}
 t^{3/2} e^{I_2t}\Ptwo(t)
  = D'_d U^-(a)\sum_{h\ge0} Z_*^{h+\ph}U^+(h+\ph)+o(1).
\end{equation}
In particular
\[
           \frac{\Ptwo(t)}{P_2(t)}
             \longrightarrow \frac{D'_d U^-(a)}{D_2 A_2}.
\]
For each $d\ge3$,
\[
           \frac{\Htwo(t)}{H_d(t)}\longrightarrow
                       \left(\frac{1-q_d}{q_d}\right)^{\xi_d},
 \qquad
           \frac{\Ptwo(t)}{\Htwo(t)}\asymp_d
                        t^{-3/2}e^{-(I_2-I_d)t}.
\]
In degree two, with $\rho=2\alpha^2$,
\[
 t^{1/2}e^{I_2t}\Htwo(t)=
 \left(D'_2+D_2\frac{\rho}{1-\rho}\right)
                       \frac{Z_*^{\ph}}{1-Z_*}+o(1),
 \qquad
 \frac{P_2^{[-2]}(t)}{H_2^{[-2]}(t)}\asymp 1/t .
\]
\end{theorem}
\begin{proof}
Only odd parameters can survive. By Proposition~\ref{prop:minusword},
their conditional probabilities are those in Lemma~\ref{lem:fixed}
with $n=w=r_d$. Use $1/(B_*Z_*)=2\alpha$ and multiply by $1/2$.
This gives~\eqref{eq:minus} and
\[
       t^{1/2}e^{I_2t}O_d(t)=D'_d\,\frac{Z_*^{\ph}}{1-Z_*}+o(1).
\]
In~\eqref{eq:minus} and~\eqref{eq:sp} the common series is bounded
below by $Z_*$ from the $h=0$ term, so division gives the limit
relative to $P_2(t)$.

For all sufficiently large $t$ we have $b_t+r_d+1\le t$.
Apply Lemma~\ref{lem:comparison}. Both joint approximations
have errors tending to zero in absolute sum and hence also on
the indicated range. In degree two sum~\eqref{eq:sqh} over
$k\ge1$, $h\ge0$. The geometric sum in $k$ is $\rho/(1-\rho)$,
which gives the other term of the square coefficient.

For $d\ge3$, $e^{I_dt}O_d(t)\to0$ since $I_d<I_2$.
In~\eqref{eq:hgh} removing $k=0$ costs $O_d(t^{-1/2})$ in
the main term since $G_t(0)=O_d(t^{-1/2})$. Shifting $h$
by $\xi_d$ multiplies that term by $Z^{\xi_d}$ with
$Z=(1-q_d)/q_d$. Thus
\[
     e^{I_dt}\bigl(\Htwo(t)-Z^{\xi_d} H_d(t)\bigr)=o(1).
\]
Use~\eqref{eq:hh} to divide by $e^{I_dt}H_d(t)$, which is
bounded away from zero. The two ratio limits and
Theorem~\ref{thm:rates} give the higher-degree conditional order.
For squares divide~\eqref{eq:minus} by the square endpoint
formula, using the same uniform bounds on the two profiles.
\end{proof}

\subsection{Transfer of the square boundary law}

\begin{corollary}[Transfer from squares and the second shift]\label{cor:transfer}
Let $a_t\ge0$ and $a_t/P_2(t)\to K$ with $0<K<\infty$.
Then $A(z)=\sum_{t\ge1}a_tz^t$ has radius $\mathcal R_2$.
It converges absolutely and uniformly on the closed disk, and
\[
 \lim_{r\uparrow1}\sqrt{1-r}\,
   \sup_{|w|=\mathcal R_2}|A'(rw)-K\mathcal P_2'(rw)|=0.
\]
The circle is a natural boundary. The derivative and increment
limits of Theorem~\ref{thm:boundary} and
Corollary~\ref{cor:holder} hold with $K C_{2,j}$ in place of
$C_{2,j}$, including zero limits off the rotation orbit.
The same sharp H\"older exponent holds. In particular, for
$a_t=\Ptwo(t)$ these conclusions hold in every degree $d\ge2$
with $K=D'_d U^-(r_d(1-\alpha))/(D_2 A_2)$.
\end{corollary}
\begin{proof}
The coefficient comparison gives the radius and convergence.
Put $e_t=t^{3/2}\mathcal R_2^t|a_t-KP_2(t)|$. By
Theorem~\ref{thm:rates}, $e_t\to0$. Uniformly on the circle,
\[
 r\mathcal R_2\,|A'(rw)-K\mathcal P_2'(rw)|
      \le\sum_{t\ge1}e_t\,r^t/\sqrt t .
\]
Apply Lemma~\ref{lem:abel} with mean zero. The nonzero
derivative limits on a dense set give the natural boundary,
and the proof of Corollary~\ref{cor:holder} applies unchanged.
The last assertion follows from Theorem~\ref{thm:minus}.
\end{proof}

In particular, taking $a_t=\pi_t$ gives $A=\Pi-1$ and
$K=c_\alpha/(D_2 A_2)$ by Proposition~\ref{prop:atoms}.
The resulting factor $K C_{2,j}$ is
$c_\alpha\Pi(w_{2,j})/(\log(1/Z_*)+2\pi i j)$.
The direction indexed here by $j$ has index $-j$ in
\cite[Section~2]{Fair}.

\begin{corollary}[Exact survival in odd degree]\label{cor:odd-fair}
For odd $d\ge3$ and every $t\ge1$,
\[
 \Ptwo(t)=\pi_t,\qquad
 \sum_{n\ge1}\Ptwo(n)z^n=\Pi(z)-1.
\]
The series identity holds coefficientwise and throughout the
closed disk $|z|\le\mathcal R_2$.
\end{corollary}
\begin{proof}
Even parameters fail the first test. Odd parameters have
probability $1/2$ and, since $r_d=1$, their word consists of
one prescribed initial one and $t-1$ independent fair bits by
Proposition~\ref{prop:minusword}. A positive fair word must
also begin with one, an event of probability $1/2$ with the
same conditional suffix law. This gives the first identity,
including $t=1$. Now $\pi_0=1$ and
$\pi_n\mathcal R_2^n\asymp n^{-3/2}$ by
Proposition~\ref{prop:atoms}, so the series identity follows
also on the circle.
\end{proof}

For example, $\pi_{14}=734/16\,384$ by
Corollary~\ref{cor:minuscount}. The equality concerns survival
alone. Even parameters can still pass the endpoint test.

Which local properties of a polynomial allow a long prescribed
run to help with survival?

\section{A 2-Adic Criterion for Polynomial Starting Values}\label{sec:polynomials}

The two shifts illustrate two separate requirements. A critical
value can supply a high odd frequency at low cost. To help with
survival it must also satisfy the prefix inequalities, including
the very first one. We give a rate criterion and identify a
regime with the same oscillations as for squares.

\subsection{Critical points and admissible values}

Let $f\in\Z[X]$ have degree at least two and positive leading
coefficient. To define every coefficient, including those
from the first few blocks, put $Y_f(m)=\max\{f(m),0\}$ and set
\[
 P_f(t)=\Prob\{\sigma(Y_f(m))>t\},\qquad
 H_f(t)=\Prob\{T^t(Y_f(m))>Y_f(m)\}.
\]
A zero start contributes to survival and fails the strict
endpoint test. For example, $f(X)=X^2-4$ at $t=1$ gives
starts $0,5$, hence $P_f(1)=1$ and $H_f(1)=1/2$.
We interpret $P_f(t)/H_f(t)$ as a conditional probability
only when survival implies the endpoint event and $H_f(t)>0$.

For the local analysis we evaluate $f$ itself in $\Z_2$, where
the branches of $T$ are $x/2$ and $(3x+1)/2$ on even and odd
inputs, respectively. Since $\B_t$ represents every residue
modulo $2^t$ once, the first $t$ parities of this $2$-adic
polynomial have the Haar sampling law by Lemma~\ref{lem:parity}.
For all sufficiently large $t$ we have $Y_f(m)=f(m)>3^t$
throughout $\B_t$. Only from this point on do we use the Haar
law and Lemma~\ref{lem:offset} for the integer events. Changing
finitely many coefficients adds a polynomial to a generating
function and preserves the boundary conclusions.

Call $b\in\Z_2$ \emph{admissible} if $s_j(b)>\alpha j$ for every
$j\ge1$. Let $\mathcal C$ be the set of zeros of $f'$ in $\Z_2$,
and put
\[
 \mathcal C_+=\{a\in\mathcal C:f(a)\text{ is admissible}\},\qquad
 \mathcal R_+=\{x\in\Z_2\setminus\mathcal C:f(x)\text{ is admissible}\}.
\]
For $a\in\mathcal C$ define
\[
 b_a=f(a),\qquad
 \nu_a=\operatorname{ord}_{X=a}\bigl(f(X)-b_a\bigr),\qquad
 \kappa_a=\frac{\log2}{\nu_a}.
\]
Write $\beta_a=\lim_{j\to\infty}s_j(b_a)/j$ whenever this
limit exists. Then $\beta_a\ge\alpha$ at an admissible value.
To display the cost of a prescribed fraction $\lambda$ of the
word, put $z_\alpha=\alpha/(1-\alpha)$ and
$M(z)=(1+z)/2$. This is the generating function of one fair bit, with
$M(q/(1-q))=B(q)$ in the notation of Section~\ref{sec:transition}.
In particular $M(z_\alpha)=B_*$. For $0<u<1$ define $I(u)$ and
for $u\le\alpha$ define $I_+(u)$ by
\[
 I(u)=u\log(2u)+(1-u)\log(2(1-u)),\qquad
 I_+(u)=
 \begin{cases}
 0& u\le1/2,\\ I(u)&1/2<u\le\alpha .
 \end{cases}
\]
For $a\in\mathcal C_+$ with a limiting frequency put
\begin{equation}\label{eq:poly-cost}
 \Phi_a(\lambda)=\lambda\kappa_a+(1-\lambda)I_+\!\left(
             \frac{\alpha-\lambda\beta_a}{1-\lambda}\right)
 \quad(0\le\lambda<1),\qquad \Phi_a(1)=\kappa_a .
\end{equation}

\begin{theorem}[Polynomial starts, Main Theorem III]\label{thm:general}
\emph{With an admissible regular parameter.}
Suppose $\mathcal R_+\ne\varnothing$ and $\beta_a$ exists
for each $a\in\mathcal C_+$. Then
\begin{equation}\label{eq:poly-rate}
 \lim_{t\to\infty}-\frac1t\log P_f(t)
 =\min\left(\{I_2\}\cup
   \left\{\min_{0\le\lambda\le1}\Phi_a(\lambda):a\in\mathcal C_+\right\}\right).
\end{equation}
This rate is strictly smaller than $I_2$ if and only if
some $a\in\mathcal C_+$ satisfies
\begin{equation}\label{eq:criterion}
 \kappa_a<\Theta(\beta_a),\qquad
 \Theta(\beta)=I_2+(\beta-\alpha)\log z_\alpha .
\end{equation}
If $\kappa_a>\Theta(\beta_a)$ for every $a\in\mathcal C_+$, then
there is a constant $c_f>0$ such that
\begin{equation}\label{eq:poly-profile}
    \lim_{t\to\infty}\frac{P_f(t)}{P_2(t)}=c_f .
\end{equation}

\emph{Without an admissible regular parameter.}
Suppose $\mathcal R_+=\varnothing$. No frequencies are required.
If $\mathcal C_+\ne\varnothing$, then
$P_f(t)\asymp_f\exp(-t\min_{a\in\mathcal C_+}\kappa_a)$.
If $\mathcal C_+=\varnothing$, then $P_f(t)=0$ for all sufficiently large $t$.
\end{theorem}

When the regular set contains an admissible parameter and equality
occurs in~\eqref{eq:criterion} with no strict improvement anywhere,
the rate is $I_2$. The theorem gives no subexponential factor
at this boundary.

\subsection{The local distribution of parity words}
A parameter ball of mass $2^{-k}$ need not map to a ball of
the same depth. Near $a\in\mathcal C$, roughly $\nu_a k$ parity
bits can be prescribed at this cost. This is the origin of the
term $\lambda\kappa_a$ in~\eqref{eq:poly-cost}. Compare the local
charts in \cite[Sections~4 and~6]{Ram}. We work directly on small
balls to keep track of the parameter masses.

\begin{lemma}[Parameter balls]\label{lem:local}
Up to the finitely many critical points, the parameter space admits
a partition into the following pieces.
\begin{enumerate}
\item Finitely many balls on each of which $f$ has uniform image on
a ball of fixed positive depth.
\item For each $a\in\mathcal C$ and all sufficiently large $k$,
the shell $v_2(m-a)=k$ of mass $2^{-k-1}$. It splits into a bounded
number of equal subballs on each of which $f$ has uniform image on
a ball of depth $n=\nu_a k+O_f(1)$. Its prescribed word agrees
with that of $b_a$ except possibly in the last $O_f(1)$ positions.
\end{enumerate}
All parameter balls in this partition consist of regular points.
\end{lemma}
\begin{proof}
An integral $2$-adic polynomial with odd linear coefficient and
even coefficients in degrees at least two preserves the valuation
of each difference, by factoring out the difference of the inputs.
It thus permutes the residues modulo every power of two.

Fix $a\in\mathcal C$ and write
$f(a+h)=b_a+\sum_{i\ge\nu}A_i h^i$, where
$\nu=\nu_a$, $c=v_2(A_\nu)$ and $e=v_2(\nu)$. For large $k$,
\[
 g_k(u)=2^{-\nu k-c}\bigl(f(a+2^ku)-b_a\bigr)
\]
has the form $A u^\nu+2^{e+1}R_k(u)$ with $A=2^{-c}A_\nu$ odd
and $R_k\in\Z_2[u]$. Thus $v_2(g'_k(u))=e$ on the odd units.
For each odd class $u_0$ modulo $2^{e+1}$ the polynomial
\[
 \frac{g_k(u_0+2^{e+1}v)-g_k(u_0)}{2^{2e+1}}
\]
has odd linear coefficient and even higher coefficients. By the
preceding observation its image is uniform for uniform $v$.
There are $2^e$ such odd classes. Each parameter subball has
mass $2^{-k-e-1}$, so together they account for $2^{-k-1}$.
The image depth is $n=\nu k+c+2e+1$, and the first $\nu k+c$
parities agree with those of $b_a$.

Choose the critical neighbourhoods disjoint and small enough to
leave at least one regular ball in their complement. At a point
$x$ of this compact complement put $j=v_2(f'(x))$. For any
$N\ge j+1$ the polynomial
$2^{-N-j}(f(x+2^Nv)-f(x))$ has odd linear coefficient and even higher
coefficients. Taking $N$ large enough to stay in the complement
and extracting a finite disjoint subcover gives the first part.
\end{proof}

\begin{proposition}[Endpoint moments]\label{prop:polymoment}
If the frequencies $\beta_a$ exist at \emph{all} critical values,
then for every $z>0$,
\begin{equation}\label{eq:poly-moment}
 \lim_{t\to\infty}\frac1t\log \E z^{s_t(Y_f(m))}
 =\max\bigl(\{\log M(z)\}\cup
   \{\beta_a\log z-\kappa_a:a\in\mathcal C\}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Take $t$ large enough for $Y_f=f$ on $\B_t$. A fixed regular
ball contributes a constant multiple of
$M(z)^t$. The shell at $a$ of index $k$ contributes, up to factors
bounded above and below in terms of $f,z$,
\[
 2^{-k}z^{s_{\min(\nu_a k,t)}(b_a)}
 M(z)^{(t-\nu_a k)_+},\qquad x_+=\max(x,0).
\]
For $\nu_a k<t$ there are $O_f(t)$ terms. Their logarithms divided
by $t$ interpolate linearly between the displayed rates up to
$o(1)$. Indeed, for every $\epsilon>0$ the frequency limits
give $|s_j(b_a)-\beta_a j|\le\epsilon j+C_\epsilon$ for all $j$,
with one constant for the finitely many critical points.
Taking the maximum over $j\le t$ and dividing by $t$ proves
uniformity. The remaining geometric tail attains the critical rate. In
\eqref{eq:poly-rate} a critical value that fails even one prefix
test has no such contribution.
\end{proof}

\subsection{Optimization of the exponential rate}

For a periodic admissible center, the comparison in
\cite[Lemma~6.2]{Ram} uses $g_\beta(q)=D(\beta,q)/\log 2$.
Here the same equation follows by minimizing the cost of the
prescribed fraction of the word. We then prove the rate for
$s_n(b_a)=\beta_a n+o(n)$ and address the equality case.

\begin{proposition}[Computing the critical rate]\label{prop:optimizer}
Let $a\in\mathcal C_+$ have limiting frequency $\beta=\beta_a$.
Thus $\alpha\le\beta\le1$. Write $\kappa=\kappa_a>0$ and use
$D(u,q)$ from Lemma~\ref{lem:tilt}, extended by affinity in $u$.
If $\kappa\ge\Theta(\beta)$, the minimum of $\Phi_a$ is $I_2$
and is attained at $\lambda=0$. Otherwise the equation
\[
      D(\beta,q)=\kappa
\]
has a unique solution $1/2<q<\alpha$. Then
\[
       \min_{0\le\lambda\le1}\Phi_a(\lambda)
       =D(\alpha,q)<I_2,\qquad
       \lambda_*=\frac{\alpha-q}{\beta-q}
\]
with the minimum attained at $\lambda_*$. In particular
$\lambda_*=1$ if $\beta=\alpha$ in the second case.
\end{proposition}
\begin{proof}
At fixed $q$ the slope of $D(u,q)$ in $u$ is
$\log(q/(1-q))$. For $1/2\le q<r\le\alpha$ the strict inequality
$D(r,q)<D(r,r)$ of Lemma~\ref{lem:tilt} therefore persists
at $u=\beta\ge r$. Thus $D(\beta,q)$ increases strictly and
continuously from $0$ to $D(\beta,\alpha)=\Theta(\beta)$.

For $1/2\le q\le\alpha$ and $u\le\alpha$ we have
$D(u,q)\le I_+(u)$. Indeed if $u\le1/2$, then
$D(u,q)\le D(1/2,q)\le0$. For $u>1/2$ use $D(u,q)\le D(u,u)$.
If $D(\beta,q)\le\kappa$ and $\lambda<1$, put
$u=(\alpha-\lambda\beta)/(1-\lambda)$. Affinity gives
\[
  D(\alpha,q)=\lambda D(\beta,q)+(1-\lambda)D(u,q)
     \le\Phi_a(\lambda).
\]
The bound at $\lambda=1$ follows from
$D(\alpha,q)\le D(\beta,q)$. In the first case take $q=\alpha$
and use $\Phi_a(0)=I_2$. In the second case take the specified
root. If $\beta>\alpha$, the choice $\lambda_*$ gives $u=q$,
so both inequalities are equalities. For $\beta=\alpha$ use
$\Phi_a(1)=\kappa$. The strict improvement is
$D(\alpha,q)<D(\alpha,\alpha)$.
\end{proof}

\subsection{From the prescribed prefix to first descent}
\begin{proof}[Proof of Theorem~\ref{thm:general}]
If $a\in\mathcal C\setminus\mathcal C_+$, a fixed prefix of $b_a$
falls below the line. By Lemma~\ref{lem:local} all sufficiently
deep shells at $a$ share this prefix. For all large $t$ they contribute zero. We treat the finitely many remaining subballs as fixed balls.

On a parameter ball with image depth $n$, call the prescribed word
viable if all of its positive prefixes satisfy the strict inequality
for survival. A viable word extends to an admissible
word by appending only ones. The corresponding output point lies
in the image ball, since the nested residue classes determined by
this infinite word have a common point in $\Z_2$. Thus a viable
word on any ball of the partition gives a point of $\mathcal R_+$.

Suppose first that $\mathcal R_+=\varnothing$. Only balls with
$n>t$ can contribute. Their mass at $a\in\mathcal C_+$ is
$O_f(e^{-\kappa_a t})$. Conversely, all parameters congruent to
$a$ modulo $2^{\lceil t/\nu_a\rceil}$ share the first $t$ parities
of $b_a$, by the expansion of $f$ at $a$. Their mass is
$2^{-\lceil t/\nu_a\rceil}$. This proves both assertions for
$\mathcal R_+=\varnothing$.

Now suppose $\mathcal R_+\ne\varnothing$. Fix a parameter in
$\mathcal R_+$ and the ball of the partition containing it.
Its prescribed word is viable. More generally, on a fixed viable
ball $J$ of image depth $n\ge1$ with $w$ prescribed ones, the
conditional survival probability $P_{f,J}(t)$ satisfies
\begin{align}
 t^{3/2}e^{tI_2}P_{f,J}(t)
  ={}&c_\alpha z_\alpha^w M(z_\alpha)^{-n}
            U^-(w-\alpha n)\nonumber\\
 &{}\cdot\sum_{h\ge0} z_\alpha^{-h-\ph} U^+(h+\ph)+o_J(1).
                                              \label{eq:ballwise}
\end{align}
This is Lemma~\ref{lem:fixed} with $Z_*=1/z_\alpha$ and
$B_*=M(z_\alpha)$.
In particular the conditional probability has order
$t^{-3/2}e^{-tI_2}$.

Consider a subball at $a\in\mathcal C_+$ with image depth $n$ and
$w$ prescribed ones. Its mass is $\asymp_f e^{-\kappa_a n}$ and
$w=\beta_a n+o(n)$ as $n\to\infty$. More precisely, for every
$\epsilon>0$ we have $|w-\beta_a n|\le\epsilon n+C_\epsilon$,
uniformly over these subballs. The proof is the same as for
Proposition~\ref{prop:polymoment}, now using only admissible
critical images and absorbing the bounded number of final
prescribed bits into $C_\epsilon$. We can bound \emph{all}
depths $n\le t$ at this critical point with one exponential tilt.
Choose $q=\alpha$ in the first case of
Proposition~\ref{prop:optimizer} and the specified root otherwise.
Then $D(\beta_a,q)\le\kappa_a$ and
$D(\alpha,q)=\min\Phi_a$. For any $1/2<q<1$, the conditional
probability of meeting the endpoint test on such a ball is at most
\begin{equation}\label{eq:critical-tilt}
 \exp\left\{-tD(\alpha,q)+nD(\beta_a,q)
        +(w-n\beta_a)\log\frac{q}{1-q}\right\}.
\end{equation}
Indeed for a suffix with $s$ ones, the change of measure costs
$B^{t-n} Z^s$ with $B=1/(2(1-q))$ and $Z=(1-q)/q$. Use
$s>\alpha t-w$, expand the exponent and bound the tilted
probability by one. This estimate needs only the endpoint test.

Multiplying by the mass of the ball gives
$\exp\{-t\min\Phi_a+o(t)\}$ as an upper bound, uniformly in
$n\le t$ since $|w-n\beta_a|=o(t)$ uniformly there.
There are $O_f(t)$ such subballs. Those with $n>t$ have
total mass $O_f(e^{-\kappa_a t})$, and $\kappa_a\ge\min\Phi_a$.
The finitely many fixed balls have already been treated.
This proves the required lower bound on the rate in~\eqref{eq:poly-rate}.

For the reverse bound the regular rate is attained on a fixed
viable ball, and the congruence at $a$ gives surviving mass
at least $2^{-\lceil t/\nu_a\rceil}$. This already gives the
optimal rate for an improving point with $\beta_a=\alpha$,
where $\lambda_*=1$.
It remains to consider an improving critical value with
$\beta_a>\alpha$. Use $q$ and $\lambda=\lambda_*$ from
Proposition~\ref{prop:optimizer}, so $0<\lambda<1$. Take
$k=\lfloor\lambda t/\nu_a\rfloor$. Every prescribed word in this
shell is viable for large $t$. It follows the admissible orbit of
$b_a$ until it has accumulated an excess $(\beta_a-\alpha)n+o(n)$,
and only a bounded number of prescribed bits remain.
Fix one subball, put $L=t-n$ and prescribe $s=b_t-w$ ones in
the suffix. This is feasible for large $t$ since
\[
           \frac{s}{L}\longrightarrow
             \frac{\alpha-\lambda\beta_a}{1-\lambda}=q\in(1/2,\alpha).
\]
Both the initial and final heights of this suffix are positive.
For each word choose a minimizing index of $S_i-is/L$ among
$0\le i<L$, taking the first in case of ties. The centered
increments sum to zero, so the rotation starting just after
that index stays on or above the chord, also after wraparound.
Given the rotated word and the index we can recover the original
word. Each output thus has at most $L$ preimages, including for
periodic words. At least $\binom{L}{s}/L$ words stay above the
barrier, since both ends of the chord are strictly positive. Stirling's bounds therefore give surviving
mass at least $\exp\{-t\Phi_a(\lambda)+o(t)\}$, including the
mass of the subball. This proves~\eqref{eq:poly-rate}.
Proposition~\ref{prop:optimizer} gives~\eqref{eq:criterion}.

Finally suppose $\kappa_a>\Theta(\beta_a)$ at each admissible
critical value. Tilt the free suffix to $\alpha$ and prescribe
the endpoint $\lceil\alpha t\rceil+h$. Apart from a bounded factor,
the weight multiplying the tilted path probability is
\[
 e^{-tI_2}z_\alpha^{-h-\delta_t}
 \exp\{w\log z_\alpha-n\log M(z_\alpha)-\kappa_a n\}.
\]
Since $\beta_a\log z_\alpha-\log M(z_\alpha)=\Theta(\beta_a)$,
the exponential in braces is $O_f(e^{-\epsilon n})$ for some
$\epsilon>0$. For $n\le t/2$ Lemma~\ref{lem:ballot} bounds the
tilted probability by $O((n+1)(h+2)t^{-3/2})$. The weights are
summable in $n$ and $h$, with boundedly many subballs at each
depth. For $t/2<n\le t$ the exponential weight suffices, and
for $n>t$ use $\kappa_a>\Theta(\beta_a)\ge I_2$.
In both latter ranges the scaled total tends to zero exponentially.
Thus one can sum~\eqref{eq:ballwise} over the viable balls
with their parameter masses $\omega(J)$ and then remove the
truncation in $n$. On division by~\eqref{eq:sp} the positive
phase factor cancels, leaving
\[
 c_f=\frac{c_\alpha}{D_2 A_2}\sum_{J\ {\rm viable}}
     \omega(J)z_\alpha^{w_J}M(z_\alpha)^{-n_J}
                U^-(w_J-\alpha n_J).
\]
The bounds just proved and the fixed viable ball make this
constant finite and positive. This proves~\eqref{eq:poly-profile}.
\end{proof}

\subsection{Quadratic critical points and three cubics}

\begin{corollary}[Endpoint comparison]\label{cor:simple}
Suppose every critical point of $f$ in $\Z_2$ has $\nu_a=2$.
This includes the case of no critical points. Then
$H_f(t)/H_2(t)$ converges to a finite positive constant.
No frequency or admissibility assumption is needed.
\end{corollary}
\begin{proof}
In the partition of Lemma~\ref{lem:local} there are $O_f(1)$
balls $J$ at each image depth $n$, with
$\omega(J)\ll_f 2^{-n/2}$. For any prescribed count $w\le n$ we have
\[
 \omega(J) B_*^{-n}Z_*^{-w}\ll_f(\sqrt{2}\,\alpha)^n,
 \qquad \sqrt{2}\,\alpha<1.
\]
For $2n\le t$, the tilted atom bound in the proof of
Lemma~\ref{lem:fixed} gives a summable majorant after multiplication
by $\sqrt t e^{I_2t}$ and summation over $h$. For $t/2<n\le t$
use the bound one on the tilted atom, at the additional cost of
$\sqrt t$. For $n>t$ use the total parameter mass $O_f(2^{-t/2})$
and $I_2<\log(2\alpha)<(\log 2)/2$. Both tails vanish after
scaling. We may therefore sum~\eqref{eq:fixedhigh}, including
nonviable prefixes. Division by~\eqref{eq:sh} gives the positive
limit
\[
 \frac{c_\alpha(1-\rho)}{D_2}
    \sum_J \omega(J) B_*^{-n_J}Z_*^{-w_J},
 \qquad \rho=2\alpha^2 .
\]
\end{proof}

\begin{corollary}[Three cubics]\label{cor:cubics}
For the three polynomials below the orders of the probabilities
and of their ratio are as follows. The interval bound in the first row holds
for all sufficiently large $t$.
\[
\begin{array}{lccc}
\toprule
 f(X)&P_f(t)&H_f(t)&P_f(t)/H_f(t)\\
\midrule
 X^3-1 & e^{-I_3t} & e^{-I_3t} & \in[\epsilon_3,1-\epsilon_3]\\
 X^3-2 & t^{-3/2} e^{-I_2t} & e^{-I_3t} &
       t^{-3/2}e^{-(I_2-I_3)t}\\
 2X^3-3X^2 & t^{-3/2}e^{-I_2t} & t^{-1/2}e^{-I_2t} & t^{-1}\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
The first two rows follow from Theorems~\ref{thm:rates}
and~\ref{thm:minus}, with the exact survival law in
Corollary~\ref{cor:odd-fair} for the second row. For $X^3-2$ the critical value $-2$ goes
to $-1$ after an even first step. It fails the first prefix
test, although its limiting odd frequency is one. The regular
parameter $1$ maps to $-1$, a fixed point with all bits odd.
The same argument works for $X^d-2$ in every degree $d\ge2$.
In particular its moment rates in~\eqref{eq:poly-moment} agree
with those of $X^d-1$.

For $g(X)=2X^3-3X^2$, the derivative $6X(X-1)$ has two
zeros. The expansions $g(x)=x^2(2x-3)$ and
$g(1+x)=-1+x^2(3+2x)$ give local degree two at both. Only
the value $-1$ is admissible. In the shell $v_2(m-1)=k$,
the word begins with $2k$ ones, with only a bounded number of
additional bits prescribed by Lemma~\ref{lem:local}. For large
$k$ the excess after the ones exceeds the maximum possible loss
in these additional bits. Appending only ones therefore gives
an admissible value at a regular parameter. Since
$(\log 2)/2>\Theta(1)$, Theorem~\ref{thm:general} gives
$P_g(t)/P_2(t)\to c_g>0$. Corollary~\ref{cor:simple} supplies
the endpoint comparison. This proves the last row.
\end{proof}

\begin{corollary}[Natural boundary for polynomial starts]\label{cor:poly-boundary}
Suppose $\mathcal R_+\ne\varnothing$ and each $a\in\mathcal C_+$
has a limiting frequency $\beta_a$ with
$\kappa_a>\Theta(\beta_a)$. Then the survival series
$\sum_{t\ge1}P_f(t)z^t$ has natural boundary $|z|=\mathcal R_2$
and satisfies Corollary~\ref{cor:transfer} with $K=c_f$ from
\eqref{eq:poly-profile}. This applies in particular to
$2X^3-3X^2$.
\end{corollary}
\begin{proof}
Use the strict inequalities in Theorem~\ref{thm:general}
and apply Corollary~\ref{cor:transfer}. For the cubic the
hypotheses were checked in Corollary~\ref{cor:cubics}.
As usual, changing finitely many initial coefficients adds a
polynomial and does not affect the conclusion.
\end{proof}

If all the inequalities are weak and some are equalities,
Theorem~\ref{thm:general} still gives the radius. The rate
alone does not supply the ratio used in this argument.

Finally take $f(X)=X^d-1$. Its only critical point is zero,
with $\nu_0=d$ and $\beta_0=1$. For large $k$ the prescribed
word $1^{dk}0^{r_d}$ is viable, so the same continuation argument
gives $\mathcal R_+\ne\varnothing$. The improvement criterion becomes
\[
 \frac{\log 2}{d}<\Theta(1)=\log(2\alpha)
 \quad\Longleftrightarrow\quad q_d<\alpha .
\]
In the improving case $D(1,q_d)=\log(2q_d)$ identifies the
optimizer in Proposition~\ref{prop:optimizer}, recovering both
$I_d$ and $\lambda_d$. The transition between squares and cubes
is exactly the pair of inequalities $2^{-2/3}<\alpha<2^{-1/2}$.

\section*{Formal verification and reproducibility}

The Lean~4 project covers the 66 numbered results in Sections~1--8.
A single result may use several Lean theorems. For instance, Corollary~\ref{cor:odd-fair} combines
the integer counting law, the one-bit decomposition for fair
words and absolute convergence on the closed disk. The project
starts with the integer map and
uniform counting on $\B_t$. The first descent time takes values in
the extended natural numbers, with value $\infty$ at zero. The proof relates its tail event to the prefix inequalities, rules out ties in the
required time window and proves positivity of the denominators
before forming conditional probabilities. In the polynomial
criterion, existence of the specified odd frequencies remains a
hypothesis wherever it is required.

The written and formal proofs sometimes take different routes.
For instance, the lower bound in Section~\ref{sec:polynomials}
selects one endpoint at the optimizing prefix fraction. The
formal proof takes a slightly larger prefix fraction, controls
a band of suffix counts and then lets the extra fraction tend to
zero. In Theorem~\ref{thm:boundary} we compute the Fourier coefficient
by integrating against $\mu_d$. The formal proof sums separate
contributions for each word length. It also verifies the
approximation by trigonometric polynomials on the circle,
the weighted Abel limits, termwise differentiation and the
exclusion of an analytic germ at every boundary point. Separate
statements give the Fourier formula and radial limits for every
integer frequency, and divergence of ordinary partial sums
on the higher-degree survival circle. For the radial increment in
Corollary~\ref{cor:holder} it uses the real and imaginary parts
of the quotient and l'H\^opital's rule.
The file \texttt{verification.md} gives the correspondence between
statements, definitions and hypotheses, with links to both
sources and a discussion of these differences.

The project fixes Lean~4.36.0 and Mathlib~v4.36.0. The build
and audit commands are in \texttt{README.md}. The dependency
audit permits only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. Lean checks the formal proofs. Assessing
the correspondence with the English statements, the written
arguments and the historical attributions requires human judgment.
The comparison with the external right-limit criterion
of \cite{BS} is outside the formalization. Separate Python
scripts reproduce the finite samples.

\section*{Use of artificial intelligence}
Yakun Wang initiated and directed the project, contributed preliminary mathematical ideas, and provided feedback throughout. The core mathematical approach and some of the main results emerged through iterative discussions between the author and OpenAI's GPT-6.2 and GPT-6.3 models. The models then substantially extended these initial ideas, developed and drafted the mathematical proofs, formalized the main results in Lean, and prepared and revised the manuscript. All main results have been formally verified in Lean; the author has not independently checked every step of the informal proofs.

\end{document}